\documentclass[12pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=2.5cm,vmargin=2cm,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{times}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{indentfirst,enumitem,needspace}

\usepackage{tikz}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[all]{hypcap}

\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=black,
  bookmarksnumbered=true
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}{Conjecture}[section]
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\theoremstyle{remark}

\setlist[enumerate,1]{label=(\arabic*),ref=\arabic*}
\newcommand{\partref}[1]{\textup{(\ref{#1})}}

\newcommand*{\papertitle}{Hamilton transversals in strongly rainbow-connected\\ collections of tournaments}
\newcommand*{\authors}{}
\newcommand*{\affiliation}{}
\newcommand*{\email}{}
\title{\papertitle}
\author{\authors%
  \ifx\email\empty\else\thanks{Corresponding author: \email}\fi
  \ifx\affiliation\empty\else\\\affiliation\fi}
\newcommand{\TT}{\mathbf T}
\newcommand{\arc}[1]{\overrightarrow{#1}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\pa}{\mathcal A}
\newcommand{\pb}{\mathcal B}
\newcommand{\allto}{\Rightarrow}
\newcommand{\HH}{\mathbf H}
\definecolor{deepblue}{RGB}{19,69,103}
\definecolor{c0}{HTML}{135DAD}
\definecolor{c1}{HTML}{B03E23}
\definecolor{c3}{HTML}{813CA1}
\usetikzlibrary{arrows.meta,calc}
\hypersetup{pdftitle={Hamilton transversals in strongly rainbow-connected collections of tournaments},pdfauthor={}}
\author{Ning Wang\thanks{School of Mathematics and Statistics,
		Ningxia University, Yinchuan 750021, China.
		\texttt{wangn0606@163.com}.}}

\date{}
\begin{document}
\maketitle

\begin{abstract}
Chakraborti, Kim, Lee and Seo conjectured that, for sufficiently large $n$, every strongly rainbow-connected collection of $n$ tournaments on $n$ vertices has a transversal Hamilton cycle. Le disproved the conjecture for every $n\ge7$. We prove that the conclusion holds for sufficiently large $n$ if at least $n-6$ tournaments are strong. This bound is sharp. For every $n\ge7$ and every integer $0\le h\le n-7$, we construct a strongly rainbow-connected collection with exactly $h$ strong tournaments and no transversal Hamilton cycle.

\smallskip\par\noindent\textit{Keywords.} Tournaments, rainbow paths, Hamilton cycles, transversals.
\end{abstract}

\section{Introduction}\label{sec:intro}

Every tournament has a Hamilton path~\cite{Redei}, and every strong tournament of order at least three has a Hamilton cycle~\cite{Camion}. Chakraborti, Kim, Lee and Seo~\cite{CKLS} proved transversal versions of these results.

Let $\TT=(T_i:i\in\Gamma)$ be a collection of tournaments, possibly with repetitions, on a common vertex set $V=V(\TT)$.
Its colour set is $\Gamma=\Gamma(\TT)$ and $|\TT|=|\Gamma|$.
Write $E(D)$ for the arc set of a digraph $D$.

\begin{definition}\label{def:col}
A colouring of a digraph $D$ with $V(D)\subseteq V$ gives each arc $e$ a colour $c\in\Gamma$ with $e\in E(T_c)$.
We call $D$ \textbf{rainbow} if its arcs can be given distinct colours, and a \textbf{$\TT$-transversal} if, in addition, $V(D)=V$ and every colour in $\Gamma$ is used.
\end{definition}

All paths and cycles are directed.
A digraph is \textbf{strongly connected}, or \textbf{strong}, if each vertex can reach every other vertex by a path.
The collection $\TT$ is \textbf{strongly rainbow-connected} if for all distinct $x,y\in V$ there is a rainbow path from $x$ to $y$ in $\TT$.

For sufficiently large $n$, Chakraborti et al.~\cite[Theorems~1.3 and~1.4]{CKLS} proved that every collection of $n-1$ tournaments on $n$ vertices has a transversal Hamilton path. For a collection of $n$ tournaments on $n$ vertices, they obtained a transversal Hamilton cycle provided that at least $n-1$ tournaments are strong. In general, $n-2$ do not suffice~\cite[Proposition~1.5]{CKLS}.

A transversal Hamilton cycle gives a rainbow path between every ordered pair of distinct vertices. Chakraborti et al.~\cite[Section~5]{CKLS} conjectured that this necessary condition is also sufficient for large $n$.

\begin{conjecture}\label{conj:strong-rainbow}
For all sufficiently large $n$, every strongly rainbow-connected collection of $n$ tournaments on $n$ vertices contains a transversal Hamilton cycle.
\end{conjecture}

Le~\cite[Theorem~1]{Le} gave counterexamples to Conjecture~\ref{conj:strong-rainbow} for every $n\ge7$.
We prove that strong rainbow connectivity lowers the threshold for the number of strong tournaments from $n-1$ to $n-6$ for sufficiently large $n$.

\begin{theorem}\label{main}\leavevmode
\begin{enumerate}
\item\label{part:positive}
For all sufficiently large $n$, let $\TT$ be a collection of $n$
tournaments on the same set of $n$ vertices. If at least $n-6$ of
these tournaments are strong, then $\TT$ has a transversal Hamilton cycle
if and only if $\TT$ is strongly rainbow-connected.

\item\label{part:negative}
For every $n\ge7$ and every integer $h$ with $0\le h\le n-7$,
there exists a strongly rainbow-connected collection of $n$ tournaments
on the same set of $n$ vertices such that exactly $h$ of these
tournaments are strong and the collection has no transversal Hamilton cycle.
\end{enumerate}
\end{theorem}

In Section~\ref{sec:ends} we show that a counterexample to Theorem~\ref{main}\partref{part:positive} would yield disjoint sets $X,Y$ with $1\le |Y|\le |X|\le3$ for which no rainbow path from $Y$ to $X$ contains $X\cup Y$. We then construct such a path in each possible case.
In Section~\ref{sec:construction} we extend a seven-vertex construction to prove part~\partref{part:negative}.

\setlist[enumerate,1]{label=(\roman*),ref=\roman*}
\section{Preliminaries}\label{sec:prelim}

We follow~\cite[Chapter~1]{BJG} for digraph terminology and~\cite[Definition~1.1 and Section~2.1]{CKLS} for collections of tournaments.
Write $[m]=\{1,\ldots,m\}$ for every integer $m\ge0$, with $[0]=\varnothing$.
Our digraphs have no loops or parallel arcs.
A tournament is an orientation of a complete graph.
Write $e(D)=|E(D)|$ and $D\setminus U=D[V(D)\setminus U]$ for $U\subseteq V(D)$.
We write $\arc{uv}$ or $u\to v$ for an arc from $u$ to $v$.
For disjoint vertex sets $U,W$, write $U\allto W$ if $u\to w$ for all $u\in U$ and $w\in W$.
In notation for vertex sets, we may write $u$ in place of $\{u\}$.

A path $P=p_0\cdots p_m$ in a digraph $D$ consists of distinct vertices with $\arc{p_{i-1}p_i}\in E(D)$ for every $i\in[m]$.
Its length is $e(P)=m$, possibly zero.
Write $P[p_i,p_j]=p_i\cdots p_j$ for $0\le i\le j\le m$.
A path $P$ from $U$ to $W$ starts in $U$ and ends in $W$. Following Bang-Jensen and Yeo~\cite[Section~2]{BJY}, we call such a path a \textbf{$(U,W)$-path} if no internal vertex lies in $U\cup W$.
When $U\cap W=\varnothing$, let $p_j$ be the first vertex of $W$ on $P$ and $p_i$ the last vertex of $U$ before $p_j$. Then $P[p_i,p_j]$ is a $(U,W)$-path.
A path or cycle is Hamilton if its vertex set is that of the ambient digraph or collection.

For distinct $u,v\in V$, set $C(\arc{uv})=C_{\TT}(\arc{uv})=\{i\in\Gamma:\arc{uv}\in E(T_i)\}$.
An arc of $\TT$ is an ordered pair $\arc{uv}$ with $C(\arc{uv})\ne\varnothing$.
For $0<\alpha\le1$, let $\TT^\alpha$ be the digraph on $V$ with arc set $\{e:|C(e)|\ge\alpha|\TT|\}$.
For $U\subseteq V$ and $A\subseteq\Gamma$, write $\TT[U]=(T_i[U]:i\in\Gamma)$, $\TT_A=(T_i:i\in A)$ and $\TT_A^\alpha=(\TT_A)^\alpha$.

For $A'\subseteq A\subseteq\Gamma$, a rainbow colouring of $D$
is \textbf{$A$-rainbow} if all its colours belong to $A$,
and \textbf{$(A,A')$-rainbow} if, in addition, every colour
in $A'$ is used. Write $u\xrightarrow{c}v$ for an arc $uv$ of colour
$c\in C(\arc{uv})$.
Unless stated otherwise, every path $P$ in $\TT$ has a
fixed rainbow colouring. Write $\col(P)$ for the set of
colours used on $P$.
For a path $P$ in $\TT_A$, we have $\col(P)\subseteq A$.
Paths in an individual tournament $T_i$ need not be rainbow.

\begin{definition}\label{def:partition}
For positive integers $\ell,r$ and $0\le\gamma\le1$, an $\HH(\ell,\gamma)$-partition~\cite[Definition~2.1]{CKLS} of a tournament $T$ is a tuple $(W_1,\ldots,W_r,w_1,\ldots,w_{r-1})$ in which the sets $W_i$ and $\{w_i\}$ are disjoint with union $V(T)$, $\gamma\ell\le|W_i|\le\ell$ for every $i\in[r]$ and $W_i\allto w_i\allto W_{i+1}$ for every $i\in[r-1]$.
\end{definition}

As usual, $a\ll b$ means that $a$ is sufficiently small in terms of $b$.
Lemma~\ref{lem:ckls}\partref{part:redei} is due to R{\'e}dei~\cite{Redei}.
Parts~\partref{part:ckpar}--\partref{part:ckfree} are Lemmas~2.2 and~3.4 and Theorem~1.3 of Chakraborti et al.~\cite{CKLS}, respectively.
The proof of~\partref{part:ckends} uses colour absorption~\cite{MMP}.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:ckls}\leavevmode
\begin{enumerate}
\item\label{part:redei} Every tournament has a Hamilton path.
\item\label{part:ckpar} For each integer $\ell\ge3$, every tournament of order at least $\ell$ admits an $\HH(\ell,1/6)$-partition.
\item\label{part:ckends} Let $0<1/N\ll\mu\ll\gamma,\alpha\le1$, where $\mu N$ is an integer.
Suppose $|V|=N$, $|\TT|=N-1$ and $T\subseteq\TT^\alpha$ is a spanning tournament.
Let $w_0,w_r$ be distinct vertices of $T$.
If $T\setminus\{w_0,w_r\}$ has an $\HH(\mu N,\gamma)$-partition as in Definition~\ref{def:partition} with $w_0\allto W_1$ and $W_r\allto w_r$ in $T$, then $\TT$ has a transversal Hamilton path from $w_0$ to $w_r$.
\item\label{part:ckfree} For sufficiently large $N$, every collection of $N-1$ tournaments on $N$ vertices has a transversal Hamilton path.
\end{enumerate}
\end{lemma}

Until the end of Section~\ref{sec:ends}, fix $\TT=(T_i:i\in\Gamma)$ on $V$, where $|\Gamma|=|V|=n$ and $n$ is sufficiently large.
Fix $S\subseteq\{i\in\Gamma:T_i\text{ is strong}\}$ with $|S|=s=n-6$ and set $J=\Gamma\setminus S$.
We refer to the colours in $S$ as strong colours and those in $J$ as exceptional colours.
The tournament $T_i$ may be strong even if $i\in J$.
For a rainbow path $P$, write $L(P)=\col(P)\cap J$ and call the arcs coloured in $J$ exceptional.

For $\varnothing\ne U\subsetneq V$, define
\[
 \Gamma_{\TT}^+(U)=\{i\in\Gamma:U\allto V\setminus U\text{ in }T_i\},\qquad
 \Gamma_{\TT}^-(U)=\Gamma_{\TT}^+(V\setminus U).
\]
Write $\Gamma^\pm(U)=\Gamma_{\TT}^\pm(U)$ when $\TT$ is fixed.
Since each $T_i$ with $i\in S$ has arcs in both directions across $(U,V\setminus U)$, $\Gamma^+(U)\cup\Gamma^-(U)\subseteq J$.
For $u\in V$, write $\Gamma^\pm(u)$ for $\Gamma^\pm(\{u\})$. Thus $\Gamma^+(u)=\{i\in\Gamma:d^-_{T_i}(u)=0\}$ and $\Gamma^-(u)=\{i\in\Gamma:d^+_{T_i}(u)=0\}$.

For $A\subseteq V$ and $R\subseteq\Gamma$, let $N_R^+[A]$ be the set of vertices $v$ for which there is an $R$-rainbow path from $A$ to $v$. Define $N_R^-[A]$ similarly using paths from $v$ to $A$.
Trivial paths give $A\subseteq N_R^+[A]\cap N_R^-[A]$.
A walk is rainbow if its arcs have distinct colours. Every rainbow walk contains a rainbow path with the same ends.

\begin{lemma}\label{lem:growth}
For $\varnothing\ne A\subseteq V$ and $R\subseteq S$,
\begin{equation}\label{growth}
 |N_R^\pm[A]|\ge\min\{n,|A|+|R|\}.
\end{equation}
If $\varnothing\ne B\subseteq V$ and there is no $R$-rainbow path from $A$ to $B$, then
\begin{equation}\label{eq:separation}
 |A|+|B|+|R|\le n.
\end{equation}
In case of equality, for every decomposition $R=R_1\mathbin{\dot\cup}R_2$ (allowing empty parts), the sets $N_{R_1}^+[A]$ and $N_{R_2}^-[B]$ partition $V$ and have sizes $|A|+|R_1|$ and $|B|+|R_2|$.
\end{lemma}
\begin{proof}
For $R'\subsetneq R$ and $c\in R\setminus R'$, suppose $N_{R'}^+[A]\ne V$.
Since $T_c$ is strong, it has an arc $u\to v$ with $u\in N_{R'}^+[A]$ and $v\notin N_{R'}^+[A]$.
Thus $v\in N_{R'\cup\{c\}}^+[A]$.
Induction on $|R|$ proves~\eqref{growth} for $N_R^+$, and reversing all $T_i$ gives the bound for $N_R^-$.

If no $R$-rainbow path joins $A$ to $B$, then for every decomposition $R=R_1\mathbin{\dot\cup}R_2$, the nonempty sets $N_{R_1}^+[A]$ and $N_{R_2}^-[B]$ are disjoint (a common vertex gives an $R$-rainbow walk from $A$ to $B$). By~\eqref{growth},
\[
n\ge |N_{R_1}^+[A]|+|N_{R_2}^-[B]|
\ge |A|+|B|+|R|.
\]
Equality forces both lower bounds to be attained and the two sets to partition $V$.
\end{proof}

\begin{lemma}\label{lem:ends}
Suppose $\TT$ has no transversal Hamilton cycle.
Let $\pa,\pb$ be disjoint families of nonempty subsets of $V$ such that the members of $\pa\cup\pb$ are pairwise disjoint and $|\bigcup_{U\in\pa\cup\pb}U|\le10$.
Suppose $|\Gamma^+(U)|\ge2$ for every $U\in\pa$ and $|\Gamma^-(W)|\ge2$ for every $W\in\pb$.
Then there are disjoint sets $X,Y\subseteq V$ with $C(\arc{xy})=\Gamma$ for all $(x,y)\in X\times Y$.
For $\pa\ne\varnothing$ we have $X=\{x_U:U\in\pa\}$ with $x_U\in U$.
For $\pb\ne\varnothing$ we have $Y=\{y_W:W\in\pb\}$ with $y_W\in W$.
If $\pa=\varnothing$, then $X=\{x\}$ with $x\in V\setminus\bigcup_{W\in\pb}W$.
If $\pb=\varnothing$, then $Y=\{y\}$ with $y\in V\setminus\bigcup_{U\in\pa}U$.
\end{lemma}
\begin{proof}
For each pair $u,v$, at least one direction has at least $n/2$ colours. Choose a spanning tournament $T\subseteq\TT^{1/2}$ and, by Lemma~\ref{lem:ckls}\partref{part:redei}, a Hamilton path $H_U$ in $T[U]$ for each $U\in\pa\cup\pb$.
If $\pa\ne\varnothing$, let $X$ consist of the first vertices $x_U$ of the paths $H_U$ with $U\in\pa$. If $\pb\ne\varnothing$, let $Y$ consist of the last vertices $y_W$ of the paths $H_W$ with $W\in\pb$.

When both families are nonempty, fix any pair $(x,y)=(x_U,y_W)$ and put $\mathcal F=\{U,W\}$. Otherwise put $\mathcal F=\pa\cup\pb$ and choose the missing representatives after partitioning the remaining vertices.
Set $D=\bigcup_{U\in\mathcal F}U$ and $\ell=\lfloor\rho n\rfloor$, where $0<1/n\ll\rho\ll1$.
Since $|V\setminus D|\ge n-10$, Lemma~\ref{lem:ckls}\partref{part:ckpar} gives an $\HH(\ell,1/6)$-partition $(W_1,\ldots,W_r,w_1,\ldots,w_{r-1})$ of $T[V\setminus D]$ with $r\ge4$.
Fix Hamilton paths $P,Q$ of $T[W_1],T[W_r]$, respectively.
If $\pa=\varnothing$, let $X=\{x\}$ with $x$ first on $P$.
If $\pb=\varnothing$, let $Y=\{y\}$ with $y$ last on $Q$.
If $\pa=\varnothing$ or $\pb=\varnothing$, keep this partition fixed and choose any $(x,y)\in X\times Y$.

Suppose $c\in C(\arc{yx})$ for the chosen pair.
Construct a path $H$ through the following vertices and paths in order:
\[
 w_{r-1},\quad Q,\quad (H_W:W\in\pb\cap\mathcal F),\quad
 (H_U:U\in\pa\cap\mathcal F),\quad P,\quad w_1.
\]
If $y=y_W$, place $H_W$ last among the paths indexed by $\pb\cap\mathcal F$.
If $x=x_U$, place $H_U$ first among those indexed by $\pa\cap\mathcal F$.
Colour the arc $y\to x$ with $c$.
For $W\in\pb\cap\mathcal F$, choose a colour in $\Gamma^-(W)$ for the arc to the first vertex of $H_W$ from the preceding vertex. For $U\in\pa\cap\mathcal F$, choose a colour in $\Gamma^+(U)$ for the arc from the last vertex of $H_U$ to the next vertex.
If $\mathcal F=\{U,W\}$ with $U\in\pa$ and $W\in\pb$, then $c\notin\Gamma^+(U)\cup\Gamma^-(W)$ since $x\in U$ and $y\in W$.
If $\mathcal F\subseteq\pa$, the sets $\Gamma^+(U)$ for $U\in\mathcal F$ are disjoint, since for distinct $U,U'\in\mathcal F$ no $T_i$ has both $U\allto U'$ and $U'\allto U$.
The same holds for $\Gamma^-(W)$ if $\mathcal F\subseteq\pb$.
Each colour set has size at least two, so we can choose distinct colours avoiding $c$.
The path $H$ has $b=|D|+|W_1|+|W_r|+1\le2\ell+11$ arcs.
Every remaining arc $e$ of $H$ belongs to $T$ and satisfies $|C(e)|\ge n/2>b$. Hence we can choose distinct unused colours for all remaining arcs.

Let $V'=(V\setminus V(H))\cup\{w_1,w_{r-1}\}$, $N=|V'|=n-b+1$ and $\TT'=\TT_{\Gamma\setminus\col(H)}[V']$.
Then $|\TT'|=N-1$ and $T[V']\subseteq(\TT')^{1/4}$ since $n/2-b\ge N/4$.
For $\mu=\lfloor2\rho N\rfloor/N$, the tuple $(W_2,\ldots,W_{r-1},w_2,\ldots,w_{r-2})$ is an $\HH(\mu N,1/32)$-partition of $T[V'\setminus\{w_1,w_{r-1}\}]$, since $\mu N/32\le\ell/6\le|W_i|\le\ell\le\mu N$ for $2\le i<r$.
As $w_1\allto W_2$ and $W_{r-1}\allto w_{r-1}$ in $T[V']$, Lemma~\ref{lem:ckls}\partref{part:ckends} gives a transversal Hamilton $(w_1,w_{r-1})$-path in $\TT'$.
Together with $H$ it forms a transversal Hamilton cycle in $\TT$, a contradiction.
\end{proof}

A rainbow path $P$ is \textbf{maximal under insertion} if no arc $u\to v$ of $P$ can be replaced by $u\xrightarrow{a}z\xrightarrow{b}v$ with $z\in V\setminus V(P)$ and distinct $a,b\in\Gamma\setminus\col(P)$.
If $P$ is maximal under insertion, $\arc{uv}\in E(P)$, $z\in V\setminus V(P)$ and $a,b\in\Gamma\setminus\col(P)$ are distinct, then $T_b$ gives
\begin{equation}\label{eq:propagate}
 a\in C(\arc{uz})\ \Longrightarrow\ b\in C(\arc{vz}).
\end{equation}

\begin{lemma}\label{lem:extend}
Let $P$ be maximal under insertion and let $A\subseteq V\setminus V(P)$.
Let $Q$ be a longest rainbow path beginning with $P$ in its given colouring and ending in $A$ or at the last vertex of $P$.
Then $Q$ is maximal under insertion and $A\setminus V(Q)\allto V(Q)$ in $T_i$ for every $i\in\Gamma\setminus\col(Q)$.
\end{lemma}
\begin{proof}
Any insertion into $Q$ would have to replace an arc outside $P$, since every colour unused on $Q$ is also unused on $P$. The longer path would still begin with $P$ in its given colouring and have the same last vertex as $Q$. Thus $Q$ is maximal under insertion.

Fix $z\in A\setminus V(Q)$. Since $Q$ omits $z$, at least two colours are unused.
Suppose $u\to z$ has an unused colour $a$ for some $u\in V(Q)$. Choose another unused colour $b$. Starting at $u$, apply~\eqref{eq:propagate} along $Q$, alternating $a$ and $b$. The last vertex of $Q$ then sends an arc to $z$ in an unused colour. Adding this arc at the end of $Q$ gives a longer rainbow path, a contradiction.
\end{proof}

\begin{lemma}\label{lem:cut}
Suppose $x,y\in V$ are distinct, $C(\arc{xy})=\Gamma$ and $\TT$ has no transversal Hamilton cycle.
For every rainbow $(y,x)$-path $P_0$, there is a nonempty set $U\subseteq V\setminus V(P_0)$ with $\max\{|\Gamma^+(U)|,|\Gamma^-(U)|\}>|U|$.
\end{lemma}
\begin{proof}
Following the longest-path argument in~\cite[Section~4]{CKLS}, choose a longest rainbow $(y,x)$-path $P=p_1\cdots p_k$ with $V(P_0)\subseteq V(P)$.
Set $D=\Gamma\setminus\col(P)$.
Then $3\le k<n$, since $C(\arc{yx})=\varnothing$ and a spanning path closes with $\arc{xy}$ in the unused colour.
The maximality of $e(P)$ excludes an insertion into $P$.

\emph{Case 1. $k=n-1$.}
Write $D=\{a,b\}$, $V\setminus V(P)=\{z\}$ and $p_{k+1}=p_1$.
Implication~\eqref{eq:propagate} holds also for $p_k,p_1$, since otherwise $p_k\to z\to p_1$ closes a transversal Hamilton cycle.
For $i\in[k]$ and distinct $d,f\in D$,
\begin{equation}\label{eq:alternation}
 d\in C(\arc{p_i z})\quad\Longleftrightarrow\quad f\in C(\arc{p_{i+1}z}),
\end{equation}
since iterating the implication $2k$ times returns to $(p_i,d)$.
If $|D\cap C(\arc{p_1z})|\ne1$, then $D\subseteq\Gamma^+(z)$ or $D\subseteq\Gamma^-(z)$, so take $U=\{z\}$.
Otherwise $k$ is even and, after interchanging $a,b$ if necessary, $D\cap C(\arc{p_i z})$ equals $\{a\}$ for odd $i$ and $\{b\}$ for even $i$.

Let $c_i$ be the colour of $p_i\to p_{i+1}$ for $i\in[k-1]$.
Independently replace $p_1p_2p_3$ by $p_1\xrightarrow{a}z\xrightarrow{b}p_3$ and $p_2p_3p_4$ by $p_2\xrightarrow{b}z\xrightarrow{a}p_4$ in $P$.
Each new $(y,x)$-path has $n-1$ vertices, so any insertion would give a transversal Hamilton cycle using $x\to y$.
Thus~\eqref{eq:alternation} holds with missing vertex $p_i$ and unused colours $c_{i-1},c_i$ for $i=2,3$.
For $i=2$, $c_2\notin C(\arc{p_3p_2})$ gives $c_1\notin C(\arc{p_4p_2})$.
For $i=3$, $c_3\notin C(\arc{p_4p_3})$ gives $c_2\notin C(\arc{zp_3})$ and then $c_3\notin C(\arc{p_2p_3})$.
Hence
\[
 p_1\xrightarrow{a}z\xrightarrow{b}p_3\xrightarrow{c_3}p_2\xrightarrow{c_1}p_4
\]
replaces the first three arcs, and $x\xrightarrow{c_2}y$ closes the cycle.

\emph{Case 2. $k\le n-2$.}
Let $A=\{z\in V\setminus V(P):D\subseteq C(\arc{zy})\}$.
For $z\in V\setminus(V(P)\cup A)$, $|D\cap C(\arc{yz})|\ge1$.
Since $|D|\ge3$, \eqref{eq:propagate} gives $|D\cap C(\arc{p_2z})|\ge2$ and then $D\subseteq C(\arc{p_i z})$ for $3\le i\le k$.

Apply Lemma~\ref{lem:extend} to $P,A$ and let $v$ be the last vertex of the resulting path $Q$.
Write $D'=\Gamma\setminus\col(Q)$.
Since $v\in A\cup\{x\}$, $D'\subseteq D\subseteq C(\arc{vy})$.
If $V(Q)=V$, the unique colour of $D'$ on $v\to y$ closes a transversal Hamilton cycle.
Hence $|D'|=n-e(Q)\ge2$.
Set $A'=A\setminus V(Q)$ and $B'=V\setminus(V(Q)\cup A')$.
For each $i\in D'$, Lemma~\ref{lem:extend} gives $A'\allto V(Q)$ in $T_i$, and~\eqref{eq:propagate} along $Q[x,v]$ gives $v\allto B'$ in $T_i$.
If $i\in D'\cap C(\arc{ba})$ for $b\in B'$ and $a\in A'$, choose $j\in D'\setminus\{i\}$.
Adding $v\xrightarrow{j}b\xrightarrow{i}a$ at the end of $Q$ contradicts its maximal length.
Thus if $A'\ne\varnothing$, take $U=A'$, since $D'\subseteq\Gamma^+(A')$ and $|D'|=n-e(Q)>|A'|$.

If $A'=\varnothing$, apply Lemma~\ref{lem:extend} to the reverse of $Q$ and $B'$ in the collection obtained by reversing each $T_i$.
Reversing the resulting path gives a path $H$ from some $u\in B'\cup\{y\}$ to $v$ with $\Gamma\setminus\col(H)\subseteq D'\subseteq C(\arc{vu})$.
Hence $U=V\setminus V(H)\ne\varnothing$, since otherwise $v\to u$ closes a transversal Hamilton cycle.
The lemma gives $V(H)\allto U$ in every $T_i$ with $i\in\Gamma\setminus\col(H)$, so $|\Gamma^-(U)|\ge n-e(H)=|U|+1$.
\end{proof}

Let $V_0,\ldots,V_m$ be pairwise disjoint nonempty subsets
of $V$, where $m\ge2$ and $|V_i|=1$ for $1\le i<m$.
Call $V_i$ level $i$.
For $k\in[m]$, position $k$ is between $V_{k-1}$ and $V_k$.
An arc from $V_a$ to $V_j$ is forward if $a<j$ and
backward if $a>j$.
Such an arc crosses position $k$ if $a<k\le j$.
A forward arc from $V_a$ to $V_j$ is called a
\textbf{jump} if $j\ge a+2$.
A two-arc path from $V_a$ to $V_j$ through a vertex of
$V\setminus\bigcup_{i=0}^m V_i$ crosses position $k$
if $a<k\le j$.

\begin{lemma}\label{lem:exchange}\leavevmode
\begin{enumerate}
\item\label{part:exchange} Let $P=p_0\cdots p_m$ be a rainbow path with $p_i$ in level $i$ and $c_i$ the colour of $p_{i-1}\to p_i$ for $i\in[m]$.
Let $1\le k<l\le m$.
Let $R_1,R_2$ be rainbow paths from $V_a$ to $V_j$ and from $V_i$ to $V_b$, respectively, where $a<k\le j<l$ and $k\le i<l\le b$.
Assume $e(R_1)+e(R_2)\le3$,
$\col(R_1)\cap\col(R_2)=\varnothing$,
$\col(R_1)\cap\col(P)\subseteq\{c_l\}$ and
$\col(R_2)\cap\col(P)\subseteq\{c_k\}$.
Every internal vertex of $R_1$ or $R_2$ lies outside $\bigcup_{q=0}^m V_q$.
If $j>i$, suppose $C(\arc{p_jp_i})\setminus(\col(P)\cup\col(R_1)\cup\col(R_2))\ne\varnothing$.
Then there is a rainbow path from $V_0$ to $V_m$ using $R_1,R_2$ in order, subpaths of $P$ and, if $j>i$, $p_j\to p_i$.
\item\label{part:count}
Let $Q$ be a path from $V_0$ to $V_m$ with
$V(Q)\subseteq\bigcup_{j=0}^m V_j$.
Let $I\subseteq[m]$ with $|I|=b$.
Suppose that for every $i\in I$, every arc of $Q$ from
$\bigcup_{j=0}^{i-1}V_j$ to $\bigcup_{j=i}^m V_j$
has its tail in $V_{i-1}$ and its head in $V_i$.
If $Q$ contains $k\ge1$ pairwise nonconsecutive backward arcs,
then
\begin{equation}\label{count:back}
e(Q)\ge b+2k+1.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For~\partref{part:exchange}, the hypotheses give
\begin{equation}\label{eq:jump-indices}
 a<k\le i,j<l\le b.
\end{equation}
Keep $P[p_0,p_a]$ for $a>0$ and $P[p_b,p_m]$ for $b<m$.
If $a=0$ start at the first vertex of $R_1$, and if $b=m$ end at the last vertex of $R_2$.
Join $R_1$ to $R_2$ by $P[p_j,p_i]$ for $j\le i$ and by $p_j\to p_i$ otherwise (Figure~\ref{fig:exchange}).
By~\eqref{eq:jump-indices}, the subpaths of $P$ used here are vertex-disjoint and use neither $c_k$ nor $c_l$.
Since $e(R_1)+e(R_2)\le3$, the two paths have at most
one internal vertex in total. The colour conditions and the choice of $p_j\to p_i$ when $j>i$ guarantee that the resulting path is rainbow.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.27cm,y=1cm,>=Stealth,font=\small,
 q/.style={circle,draw=deepblue,fill=white,minimum size=7.25mm,inner sep=.6pt},
 cut/.style={densely dashed,deepblue!60,thick}]
\fill[deepblue!4,rounded corners] (2.5,-1.36) rectangle (7.5,1.72);
\draw[cut] (2.5,-1.36)--(2.5,1.73) node[above,deepblue] {$k$};
\draw[cut] (7.5,-1.36)--(7.5,1.73) node[above,deepblue] {$l$};
\foreach \i/\v in {0/0,1/a,2/{k-1},3/k,4/i,5/j,6/{l-1},7/l,8/b,9/m}{
 \pgfmathsetmacro{\l}{\i+(\i>4?1:0)}
 \node[q] (a\i) at (\l,0) {$p_{\v}$};}
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/7,7/8}
 \draw[->,black!32,line width=.75pt] (a\i)--(a\j);
\draw[->,deepblue,thick] (a0)--(a1);
\draw[->,deepblue,thick] (a8)--(a9);
\draw[->,c0,line width=1.18pt] (a1) to[bend left=63] node[above] {$c_l$} (a5);
\draw[->,c1,line width=1.18pt] (a4) to[bend right=35] node[below] {$c_k$} (a8);
\draw[->,c3,line width=1.18pt] (a5) to[bend right=59] node[below=1.8pt,inner sep=.2pt] {$d$} (a4);
\end{tikzpicture}
\caption{For $i<j$, a backward arc in colour $d$ joins the crossings in $c_l$ and $c_k$. Gray arrows show the order of $P$.}\label{fig:exchange}
\end{figure}

For~\partref{part:count}, since $Q$ starts in $V_0$ and ends
in $V_m$, by hypothesis, for each $i\in I$, $Q$ contains
an arc from $V_{i-1}$ to $V_i$.
There is exactly one such arc, since at least one of
$V_{i-1}$ and $V_i$ has size one.
This gives $b$ distinct forward arcs of $Q$.
A backward arc immediately before the crossing at $i$ would return from a level at least $i$ to level $i-1$, forcing an earlier forward crossing. A backward arc immediately after it would force a later forward crossing. Both contradict uniqueness. No backward arc is the first or last arc of $Q$.
Since the $k$ chosen backward arcs are pairwise nonconsecutive,
the arcs immediately preceding them and the arc immediately
following the last of them are $k+1$ distinct arcs.
None of these arcs is among the $k$ chosen backward arcs
or the $b$ forward crossings at positions in $I$. Hence
\[
e(Q)\ge b+k+(k+1)=b+2k+1,
\]
as required.
\end{proof}

\section{Proof of Theorem~\ref{main}\partref{part:positive}}\label{sec:ends}
Throughout this section $\TT$ is strongly rainbow-connected, and $S,J$ are as in Section~\ref{sec:prelim}.
For disjoint nonempty sets $Y,X\subseteq V$, we call a rainbow path $P=p_0\cdots p_m$ a \textbf{covering path} from $Y$ to $X$ if
\begin{equation}\label{eq:goal}
 p_0\in Y,\qquad p_m\in X,\qquad Y\cup X\subseteq V(P).
\end{equation}
A $(Y,X)$-path has only its two end-vertices in $Y\cup X$, whereas a covering path contains $Y\cup X$.
Reversing all tournaments preserves strong rainbow connectivity, interchanges $\Gamma^+(U)$ and $\Gamma^-(U)$, and turns a covering path from $Y$ to $X$ into one from $X$ to $Y$ with the same colours.

\subsection{Reduction to a covering path}

\begin{lemma}\label{prop:six}
Suppose $\TT$ has no transversal Hamilton cycle.
After reversing each $T_i$ if necessary, there are disjoint $X,Y\subseteq V$ for which no rainbow path satisfies~\eqref{eq:goal} and the following hold.
\begin{enumerate}
\item\label{part:sizes} $1\le |Y|\le|X|\le3$ and $|X|\ge2$.
\item\label{part:pairs} If $X=\{x,z\}$, then $|J\cap C(\arc{xz})|\ge2$, with equality only if $J\cap C(\arc{xz})=\Gamma^+(x)$.
If $Y=\{y,w\}$, then $|J\cap C(\arc{yw})|\ge2$, with equality only if $J\cap C(\arc{yw})=\Gamma^-(w)$.
Both assertions hold for either ordering of the respective pair.
\item\label{part:triples} If $|X|=3$, then $|\Gamma^+(x)|=2$ for every $x\in X$ and, when $|Y|\ge2$, $|\Gamma^-(y)|\ge2$ for every $y\in Y$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\pa$ be the family of all sets $U$ with
$\varnothing\ne U\subsetneq V$ such that $|\Gamma^+(U)|>|U|$
and $|\Gamma^+(U')|\le |U'|$ for every
$\varnothing\ne U'\subsetneq U$.
Define $\pb$ similarly with $\Gamma^-$ in place of $\Gamma^+$.
For distinct $U,U'\in\pa$, minimality gives vertices
$u\in U\setminus U'$ and $u'\in U'\setminus U$.
No colour belongs to both $\Gamma^+(U)$ and $\Gamma^+(U')$, since its tournament would contain both $u\to u'$ and $u'\to u$. Thus
\begin{equation}\label{eq:six}
 2|\pa|\le\sum_{U\in\pa}(|U|+1)
 \le\sum_{U\in\pa}|\Gamma^+(U)|\le6.
\end{equation}
No member of $\pa$ has size two: if $\{u,v\}\in\pa$, at least two of the at least three colours in $\Gamma^+(\{u,v\})$ orient the pair in the same direction, say $u\to v$, giving $|\Gamma^+(u)|\ge2$, contrary to minimality.
By~\eqref{eq:six}, if $|\pa|\ge2$, the sizes of its members
are $(1,1)$, $(1,3)$ or $(1,1,1)$.
For distinct $U,U'\in\pa$, assume $|U|=1$.
If $U'\cap U\ne\varnothing$, then $U\subseteq U'$, contrary
to their distinctness and the definition of $\pa$.
Hence the members of $\pa$ are pairwise disjoint.
The same conclusions hold for $\pb$ by reversal.

Suppose $U\in\pa$, $W\in\pb$ and $u\in U\cap W$.
By~\eqref{eq:six} and its reverse, $|U|,|W|\le5$, so choose $v\in V\setminus(U\cup W)$.
Since $\Gamma^+(U)\subseteq C(\arc{uv})$ and
$\Gamma^-(W)\subseteq C(\arc{vu})$, we have
$\Gamma^+(U)\cap\Gamma^-(W)=\varnothing$.
Since $\Gamma^+(U),\Gamma^-(W)\subseteq J$, we obtain
\(
|U|+|W|+2
\le |\Gamma^+(U)|+|\Gamma^-(W)|
\le |J|=6.
\)
If $U=W=\{u\}$, choose $i\in\Gamma^+(u)$ and $j\in\Gamma^-(u)$.
By Lemma~\ref{lem:ckls}\partref{part:ckfree}, $\TT_{\Gamma\setminus\{i,j\}}[V\setminus\{u\}]$ has a transversal Hamilton path $P$.
If $P$ starts at $v_1$ and ends at $v_{n-1}$, then $v_{n-1}\xrightarrow{j}u\xrightarrow{i}v_1$ closes $P$, a contradiction.
Hence, since neither family contains a set of size two, $(|U|,|W|)\in\{(3,1),(1,3)\}$.

Delete from either family each set of size three containing a set of size one in the other family. Denote the remaining families by $\pa_0$ and $\pb_0$.
If a member of $\pa_0$ intersects a member of $\pb_0$, one has size three and contains the other. But every such set of size three was deleted, a contradiction. Thus the members of $\pa_0\cup\pb_0$ are pairwise disjoint. Moreover,
\[
\left|\bigcup_{U\in\pa_0\cup\pb_0}U\right|
\le\sum_{U\in\pa}|U|+\sum_{W\in\pb}|W|\le10,
\]
by~\eqref{eq:six} and its reverse.
Apply Lemma~\ref{lem:ends} in $\TT$ to $\pa_0,\pb_0$, obtaining $X,Y$ with $|X\cap U|=1$ for every $U\in\pa_0$ and $|Y\cap W|=1$ for every $W\in\pb_0$.
Every rainbow path $P$ in $\TT$ from $y\in Y$ to $x\in X$ satisfies
\begin{equation}\label{eq:miss}
 V(P)\cap U=\varnothing\quad\text{for some }U\in\pa_0\cup\pb_0.
\end{equation}
Indeed, since $C(\arc{xy})=\Gamma$, Lemma~\ref{lem:cut} gives a nonempty set $A\subseteq V\setminus V(P)$ with $|\Gamma^+(A)|>|A|$ or $|\Gamma^-(A)|>|A|$.
By minimality, $A$ contains a member of $\pa\cup\pb$. If that member was deleted, it contains a set of size one in the other family, which was not deleted. Thus $A$ contains a member of $\pa_0\cup\pb_0$, proving~\eqref{eq:miss}.
Since $(X\cup Y)\cap U\ne\varnothing$ for every
$U\in\pa_0\cup\pb_0$, \eqref{eq:miss} excludes a path
from $Y$ to $X$ containing $X\cup Y$.

By Lemma~\ref{lem:ends} and~\eqref{eq:six},
$|X|=\max\{1,|\pa_0|\}\le3$ and
$|Y|=\max\{1,|\pb_0|\}\le3$.
Reverse all tournaments and interchange $X,Y$ if necessary to obtain $|Y|\le|X|$. If $|X|=|Y|=1$, strong rainbow connectivity gives a covering path. This proves~\partref{part:sizes}.

If $X=\{x,z\}$, let $U,U'\in\pa_0$ contain $x,z$, respectively. As $U\cap U'=\varnothing$, we have
\[
|J\cap C(\arc{xz})|\ge|\Gamma^+(U)|\ge|U|+1\ge2.
\]
Equality forces $U=\{x\}$ and $J\cap C(\arc{xz})=\Gamma^+(x)$.
Interchanging $x,z$ and reversing the tournaments for the pair in $Y$ proves~\partref{part:pairs}.

If $|X|=3$, then $|\pa_0|=|\pa|=3$ and equality in~\eqref{eq:six} gives $\pa_0=\{\{x\}:x\in X\}$ and $|\Gamma^+(x)|=2$ for every $x\in X$.
Suppose $|Y|\ge2$. If every member of $\pb_0$ has size one, then $|\Gamma^-(y)|\ge2$ for every $y\in Y$, as desired.
Otherwise, $\pb_0=\{\{u\},W\}$ with $|W|=3$.
Let $Y=\{u,w\}$, where $w\in W$.
Since
\(
|\{u\}\cup W|+|X|+|S|=4+3+n-6=n+1,
\)
by~\eqref{eq:separation}, there exists an $S$-rainbow
$(\{u\}\cup W,X)$-path $P$.

If $P$ starts at $u$, add $w\xrightarrow{d}u$ at the beginning
with $d\in\Gamma^-(u)$. If it starts at $v\in W$, add
$u\xrightarrow{d}v$ at the beginning with $d\in\Gamma^-(W)$.
In either case, the resulting rainbow path from $Y$ to $X$ contains $u$ and a vertex of $W$, and uses just one exceptional colour $d$.
Let $x$ be its last vertex and $X\setminus\{x\}=\{a,b\}$.
As $P$ is a $(\{u\}\cup W,X)$-path, neither $a$ nor $b$ has been visited.
Choose $i\in\Gamma^+(x)\setminus\{d\}$ and $j\in\Gamma^+(a)\setminus\{d\}$. These colours exist and are distinct because $\Gamma^+(x)$ and $\Gamma^+(a)$ are disjoint pairs.
Adding $x\xrightarrow{i}a\xrightarrow{j}b$ at the end gives
a rainbow path containing a vertex of every member of
$\pa_0\cup\pb_0$, contrary to~\eqref{eq:miss}.
This proves~\partref{part:triples}.
\end{proof}

\subsection{Exceptional colours on paths}

For disjoint nonempty sets $Y,Z\subseteq V$ with $|Y|,|Z|\le3$, set $p=7-|Y|-|Z|$.

\begin{lemma}\label{obs:ends}
Let $P$ be a rainbow $(Y,Z)$-path from $y$ to $x$.
Let $\arc{u_1v_1},\ldots,\arc{u_kv_k}$ be the arcs of
$P$ with colours in $J$, in their order along $P$
from $y$ to $x$.
\begin{enumerate}
\item\label{p:drop} If $k>p$, then for every $0\le i\le p$ there is a rainbow $(Y,Z)$-path $Q$ whose exceptional arcs belong to $\{\arc{u_jv_j}:j\in[i]\cup([k]\setminus[i+k-p])\}$ and retain their colours on $P$.
\item\label{p:equal} Suppose $k=p$ and no rainbow $(Y,Z)$-path $Q$ satisfies $L(Q)\subsetneq L(P)$.
Set $R=S\setminus\col(P)$.
For every $i\in[p]$, let $A_i=Y\cup V(P[y,u_i])$ and $B_i=Z\cup V(P[v_i,x])$.
Then $N_R^+[A_i]=V\setminus B_i$ and $N_R^-[B_i]=V\setminus A_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P_1=P[y,u]$ and $P_2=P[v,x]$ be vertex-disjoint subpaths of $P$. Set
\[
 A=Y\cup V(P_1),\qquad B=Z\cup V(P_2),\qquad
 R'=S\setminus(\col(P_1)\cup\col(P_2)).
\]
Writing $q=|L(P_1)|+|L(P_2)|$, we have
$|A|=|Y|+e(P_1)$, $|B|=|Z|+e(P_2)$ and
$|R'|=s-e(P_1)-e(P_2)+q$. Hence
\begin{equation}\label{eq:bridge}
 |A|+|B|+|R'|=|Y|+|Z|+s+q=n+1+q-p.
\end{equation}
If there is an $R'$-rainbow path from $A$ to $B$, choose a shortest one, from $a\in A$ to $b\in B$.
Add $P[y,a]$ at the beginning if $a\notin Y$ and
$P[b,x]$ at the end if $b\notin Z$.
By minimality the joining path has no internal vertex in $A\cup B$, and by the definition of $R'$ it shares no colour with $P_1$ or $P_2$. The resulting $(Y,Z)$-path is therefore rainbow. Its exceptional arcs retain their colours from $P_1$ and $P_2$.

For~\partref{p:drop}, take $u=u_{i+1}$ and $v=v_{i+k-p}$.
The subpaths retain the first $i$ and the last $p-i$ exceptional arcs, so $q=p$. By~\eqref{eq:bridge} and~\eqref{eq:separation}, the joining path exists.

For~\partref{p:equal}, take $u=u_i$ and $v=v_i$.
Then $A=A_i$, $B=B_i$, $q=p-1$ and $R'=R$, since only the exceptional arc $\arc{u_iv_i}$ is omitted.
Let $c$ be the colour of $\arc{u_iv_i}$ on $P$.
An $R$-rainbow path from $A_i$ to $B_i$ would thus give
a rainbow $(Y,Z)$-path $Q$ with $L(Q)\subseteq L(P)\setminus\{c\}$,
contrary to the hypothesis.
Thus no such joining path exists. By~\eqref{eq:bridge},
$|A_i|+|B_i|+|R|=n$.
The equality conclusion of Lemma~\ref{lem:growth}, applied to the decompositions $(R,\varnothing)$ and $(\varnothing,R)$, gives
$N_R^+[A_i]=V\setminus B_i$ and
$N_R^-[B_i]=V\setminus A_i$.
\end{proof}

\begin{lemma}\label{lem:span}
Let $P$ be a $(Y,Z)$-path from $y$ to $x$ as in Lemma~\ref{obs:ends}\partref{p:equal} with $p\ge2$, and let $d\in J\setminus L(P)$.
For every $(Y,Z)$-path $Q$ in $\TT_{S\cup L(P)\cup\{d\}}$ with $d\in L(Q)$, suppose that $Q$ starts in $Y\setminus\{y\}$ and that $|L(Q)|\ge3$ if $Q$ ends at $x$.
Then $S\subseteq\col(P)$ and $V\setminus(Y\cup Z)\subseteq V(P)$.
\end{lemma}

\begin{proof}
Let $R=S\setminus\col(P)$. Since $|L(P)|=p$ and
$e(P)=s-|R|+p$, we have
\[
|V\setminus(V(P)\cup Y\cup Z)|
=n-e(P)-|Y|-|Z|+1=|R|.
\]
Suppose $R\ne\varnothing$ and choose
$u\in V\setminus(V(P)\cup Y\cup Z)$.
By Lemma~\ref{obs:ends}\partref{p:equal},
$u\in N_R^+[A_1]\cap N_R^-[B_p]$.
Choose shortest $R$-rainbow paths from $a\in A_1$ to $u$ and from $u$ to $b\in B_p$, respectively.
The first has no vertex in $B_1$ and only $a$ in $A_1$.
The second has no vertex in $A_p$ and only $b$ in $B_p$.
Since $A_i\cup B_i=V(P)\cup Y\cup Z$, neither path has any other vertex of $V(P)\cup Y\cup Z$.
Add $P[y,a]$ at the beginning of the first path if $a\notin Y$
and $P[b,x]$ at the end of the second if $b\notin Z$. The added subpaths use only colours in $S\setminus R$, so we obtain $S$-rainbow paths $Q_1$ from $Y$ to $u$ and $Q_2$ from $u$ to $Z$ with
\[
V(Q_1)\cap V(P)\subseteq V(P[y,u_1]),\qquad
V(Q_2)\cap V(P)\subseteq V(P[v_p,x]).
\]

Let $v=v_{p-1}$.
If $uv\in E(T_d)$, then $Q_1$, $u\xrightarrow{d}v$
and $P[v,x]$ form a rainbow $(Y,Z)$-path $Q$
ending at $x$. Since $Q_1$ uses only colours in $S$
and $P[v,x]$ contains exactly one arc with a colour
in $J$, we have $|L(Q)|=2$, contrary to the hypothesis.

If $vu\in E(T_d)$, then $P[y,v]$, $v\xrightarrow{d}u$
and $Q_2$ form a rainbow $(Y,Z)$-path $Q$
starting at $y$ and using colour $d$,
again contrary to the hypothesis.

Hence $R=\varnothing$, so $S\subseteq\col(P)$.
Since $|V\setminus(V(P)\cup Y\cup Z)|=|R|=0$,
we have $V\setminus(Y\cup Z)\subseteq V(P)$.
\end{proof}

\subsection{Two targets}
Let $X=\{x,z\}$ and $Y=\{y\}$ or $\{y,w\}$.
Set $A=J\cap C(\arc{xz})$ and $B=J\cap C(\arc{zx})$.
If $|Y|=2$, set $F=J\cap C(\arc{wy})$ and
$G=J\cap C(\arc{yw})$.
Thus $A,B$ partition $J$, as do $F,G$ when $|Y|=2$.
Assume $|A|,|B|\ge2$ and, if $|Y|=2$, $|F|,|G|\ge2$.

If no path satisfies~\eqref{eq:goal}, every rainbow
$(y,x)$-path $P$ satisfies
\begin{equation}\label{eq:extend}
\begin{cases}
A\subseteq L(P), & |Y|=1,\\
\nexists\, f\in F\setminus L(P),\
a\in A\setminus L(P)\text{ with }f\ne a, & |Y|=2.
\end{cases}
\end{equation}
Otherwise, adding $x\xrightarrow{a}z$ at the end of $P$
if $z\notin V(P)$ and, when $|Y|=2$,
$w\xrightarrow{f}y$ at the beginning if $w\notin V(P)$
gives a covering path. Moreover, if $|Y|=2$ and
$(A\cap F)\setminus L(P)\ne\varnothing$,
then $\{w,z\}\cap V(P)=\varnothing$.
Otherwise at most one vertex needs to be added to $P$.

The same conclusions hold after interchanging $x$ and $z$
together with $A$ and $B$, or $y$ and $w$ together with
$F$ and $G$.
Since each defined colour set has size at least two,
\eqref{eq:extend} excludes every $S$-rainbow path
from $Y$ to $X$.

\begin{lemma}\label{lem:fourlimit}
Suppose no path satisfies~\eqref{eq:goal}.
\begin{enumerate}
\item\label{part:four}
For every $y\in Y$ and $x\in X$, there is a rainbow
$(y,x)$-path $P$ with $|L(P)|\le4$.
If $Y=\{y\}$, then $|L(P)|\le4$ for every rainbow
path $P$ starting at $y$.

\item\label{part:change}
If $|Y|=2$ and $P$ is a $(Y,X)$-path from $y$ to $x$
with $|L(P)|=4$, then there are rainbow $(w,x)$- and
$(y,z)$-paths in $\TT_{S\cup L(P)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\partref{part:four}, suppose first that $Y=\{y\}$ and some rainbow path starting at $y$ uses at least five exceptional colours.
Let $P$ be its initial subpath ending with the fifth exceptional arc, and set $R=S\setminus\col(P)$.
Since $e(P)=s-|R|+5$, we have $|V(P)|+|R|=n$ and hence $N_R^+[V(P)]=V$ by~\eqref{growth}.
Write $J\setminus L(P)=\{d\}$ and $X=\{u,v\}$ with $u\to v$ in $T_d$.
Join an $R$-rainbow path from some $a\in V(P)$ to $u$ to $P[y,a]$.
Deleting closed subwalks gives a rainbow path from $y$ to $u$ avoiding $d$, which gives a covering path after adding $u\xrightarrow{d}v$
at the end if $v$ is not on the path.
Thus every rainbow path from $y$ uses at most four exceptional colours. Strong rainbow connectivity completes this case.

Suppose $|Y|=2$. Choose a rainbow $(y,x)$-path $P$ minimizing $|L(P)|$.
Lemma~\ref{obs:ends}\partref{p:drop} with end sets $\{y\}$ and $\{x\}$ and $p=5$ gives $|L(P)|\le5$.
If equality holds, then by Lemma~\ref{obs:ends}\partref{p:equal}, with $R=S\setminus\col(P)$,
\[
V\setminus V(P)\subseteq N_R^+[A_1]\cap N_R^-[B_5].
\]
As in the proof of Lemma~\ref{lem:span}, each $u\notin V(P)$ can be reached from $y$ and can reach $x$ by $S$-rainbow paths. Indeed, extend a shortest $R$-rainbow path from $A_1$ to $u$ backwards along $P[y,u_1]$, and one from $u$ to $B_5$ forwards along $P[v_5,x]$.
If $w\notin V(P)$, take the path from $w$ to $x$. Otherwise $z\notin V(P)$, since $P$ is not a covering path, and we take the path from $y$ to $z$. Both contradict~\eqref{eq:extend}. Thus $|L(P)|\le4$.

For~\partref{part:change}, let $R=S\setminus\col(P)$. Since $P$ omits $w,z$ and uses four exceptional colours,
\[
1+|V(P)\cup X|+|R|=e(P)+3+|R|=s+7=n+1.
\]
By~\eqref{eq:separation}, take a shortest $R$-rainbow path from $w$ to $V(P)\cup X$, ending at $v$. As there is no $S$-rainbow path from $Y$ to $X$, we have $v\in V(P)\setminus X$. Joining this path to $P[v,x]$ gives a rainbow $(w,x)$-path in $\TT_{S\cup L(P)}$.
Reversal gives the required $(y,z)$-path.
\end{proof}

The next lemma treats the case in which avoiding a set $D$ of colours forces every $(Y,Z)$-path to use at least $p$ exceptional colours. We show that the paths attaining this minimum visit their internal vertices in the same order.

\begin{lemma}\label{thm:order}
Suppose no path satisfies~\eqref{eq:goal}.
Write $X=\{t,u\}$ in either order and let $w=y$
if $|Y|=1$.
Let $D\subseteq J$ with $|D|\ge2$.
Suppose that $D\subseteq C(\arc{tu})$ and, if $w\ne y$,
$D\subseteq C(\arc{yw})$.

Let $Z=X$ or $Z=\{t\}$ and set $p=7-|Y|-|Z|$.
Suppose that the following conditions hold.
\begin{enumerate}
\item\label{part:ordmin}
The minimum of $|L(P)|$ over all rainbow
$(Y,Z)$-paths $P$ in $\TT_{\Gamma\setminus D}$ is $p$.

\item\label{part:ordchange}
For every rainbow $(Y,Z)$-path $P=p_0\cdots p_m$
in $\TT_{\Gamma\setminus D}$ with $|L(P)|=p$
and every $d\in D$, each rainbow $(Y,Z)$-path $Q$
in $\TT_{S\cup L(P)\cup\{d\}}$ with $d\in L(Q)$
starts at $w\ne p_0$ and ends at $t$.
If $Z=X$, then the last vertex of such a path $Q$
also satisfies $t\ne p_m$.
\end{enumerate}

If $Z=X$ and $|Y|=2$, assume that $G=\Gamma^-(w)$
whenever $|G|=2$.
If $Z=\{t\}$, assume that $w\ne y$,
$D\subseteq\Gamma^-(w)$, and every path $Q$
in~\partref{part:ordchange} satisfies $|L(Q)|\ge3$.

Then $Z=\{t\}$, no rainbow $(Y,Z)$-path $P$ in
$\TT_{\Gamma\setminus D}$ with $|L(P)|=p$
ends with the arc $ut$, and there exists a rainbow
$(w,t)$-path $Q$ with $|L(Q)\cap D|=1$.
\end{lemma}

\begin{proof}
Let $\mathcal P$ be the family of rainbow $(Y,Z)$-paths in $\TT_{\Gamma\setminus D}$ using exactly $p$ exceptional colours. Fix $P=p_0\cdots p_m\in\mathcal P$.
By~\partref{part:ordmin}, no $(Y,Z)$-path has exceptional set properly contained in $L(P)$.
For $d\in D$, every path $Q$ in~\partref{part:ordchange} starts in $Y\setminus\{p_0\}$. If it ends at $p_m$, then $Z=\{t\}$ and $|L(Q)|\ge3$.
Thus Lemma~\ref{lem:span} gives $\col(P)=S\cup L(P)$ and $V\setminus(Y\cup Z)\subseteq V(P)$.
In particular $m=s+p$, and $V_0=Y$, $V_i=\{p_i\}$ for $1\le i<m$, and $V_m=Z$ partition $V$.

We claim that every arc between levels in $T_d$ is backward for each $d\in D$.
Suppose $a\xrightarrow{d}b$ with $a\in V_i$, $b\in V_j$ and $i<j$. Replace $P[p_i,p_j]$ by this arc, starting at $a$ if $i=0$ and ending at $b$ if $j=m$.
By~\partref{part:ordchange} the new path starts at $w\ne p_0$, so $i=0$, $a=w$ and $p_0=y\ne w$.
If $Z=\{t\}$, this contradicts $d\in\Gamma^-(w)$.
If $Z=X$, the last vertex also changes, so $j=m$ and $b=t$. Since $d\in D\subseteq G$ gives $w\to t$, we have $G\ne\Gamma^-(w)$ and hence $|G|\ge3$.
Choose $e\in D\setminus\{d\}$ and $f\in G\setminus\{d,e\}$. Then $y\xrightarrow{f}w\xrightarrow{d}t\xrightarrow{e}u$ is a covering path, a contradiction.

Each member of $\mathcal P$ visits all vertices outside $Y\cup Z$. Their order is fixed, since in any one $T_d$ with $d\in D$ the later of two internal vertices sends an arc to the earlier one.

For each $P=p_0\cdots p_m\in\mathcal P$, write $c_i$ for the colour of $p_{i-1}\to p_i$.
Let
\[
K=\{i\in[m]:c_i\in S\text{ for some }P\in\mathcal P\}.
\]
We show that either the conclusion of the lemma holds or every coloured arc crossing a position $k\in K$ occurs as the $k$th arc of some path in $\mathcal P$.

Fix $k\in K$ and an arc $v\xrightarrow{f}v'$ from $V_\alpha$ to $V_\beta$ with $\alpha<k\le\beta$.
Choose $P\in\mathcal P$ with $c_k\in S$ and put $M=\col(P)$.
If $f=c_k$, replace $P[p_\alpha,p_\beta]$ by $v\xrightarrow{f}v'$, starting at $v$ if $\alpha=0$ and ending at $v'$ if $\beta=m$.
The new path uses only colours of $M$, so by~\partref{part:ordmin} it belongs to $\mathcal P$. It cannot omit an internal vertex. Hence $\alpha=k-1$ and $\beta=k$.

Suppose $f=c_l$ with $l\ne k$. Since $T_{c_k}$ is strong, it has an arc crossing $l$.
If either selected arc crossed both positions, say from $V_a$ to $V_b$, then replacing $P[p_a,p_b]$ by that arc would remove its own colour from $P$ before reusing it. The resulting rainbow path would belong to $\mathcal P$ by~\partref{part:ordmin}, yet omit $p_{a+1}$ since $b\ge a+2$.
Apply Lemma~\ref{lem:exchange}\partref{part:exchange} to the two arcs, with the positions in increasing order and indices as in~\eqref{eq:jump-indices}.
If $j\le i$, the exchange gives a rainbow $(Y,Z)$-path in $\TT_M$.
By~\partref{part:ordmin}, it belongs to $\mathcal P$; denote it by $P'$. By the common internal vertex order, $v\xrightarrow{f}v'$ is its $k$th arc.

If $j>i$, use the backward arc $p_j\xrightarrow{d}p_i$ with any $d\in D$ in the exchange.
The resulting rainbow $(Y,Z)$-path $Q$ lies in $\TT_{M\cup\{d\}}$, has $L(Q)\cap D=\{d\}$ and, by~\partref{part:ordchange}, starts at $w\ne p_0$ and ends at $t$. Thus $a=0$ and $p_0=y$.
If $u\in V(Q)$, adding $y\to w$ at the beginning of $Q$
in a colour of $D\setminus\{d\}$ gives a covering path. Hence $u\notin V(Q)$.

If $Z=\{t\}$, suppose some path in $\mathcal P$ ends with $ut$. The common vertex order gives $p_{m-1}=u$. As $Q$ omits $u$, necessarily $b=m$. Thus $e(Q)=3$ and $c_k\in S\cap\col(Q)$, so $|L(Q)|\le2$, contrary to the hypothesis. Hence no member of $\mathcal P$ ends with $ut$, and $Q$ proves the lemma.

It remains to exclude $Z=X$ when $j>i$.
By~\partref{part:ordchange}, both ends of $P$ are
changed, so $a=0$, $b=m$ and $Q=wp_jp_it$.
Let $R=S\setminus\col(Q)$.
Since $e(Q)=3$, $L(Q)\cap D=\{d\}$ and
$c_k\in S\cap\col(Q)$, we have $|R|\ge s-2$ and
$|L(Q)\setminus D|\le1$.
Since $D\subseteq G$, $F\cap G=\varnothing$ and
$|F|\ge2$, choose $e\in F\setminus L(Q)$.
Since $|J\setminus D|\ge p=3$, choose
$g\in J\setminus(D\cup L(Q)\cup\{e\})$.

There is no $(R\cup\{g\})$-rainbow path from $y$
to $V(Q)$. Otherwise, join a shortest such path
ending at $v$ to $Q[v,t]$.
If $w$ is not on the resulting path, add $w\xrightarrow{e}y$
at the beginning. If $u$ is not on it, add $t\to u$
at the end in a colour of $D\setminus\{d\}$.
This gives a covering path, a contradiction.
Hence $N_R^+[\{y\}]\cap V(Q)=\varnothing$.
Moreover, $wv\in E(T_g)$ for every
$v\in N_R^+[\{y\}]$. Otherwise an $R$-rainbow path
from $y$ to $v$ followed by $v\xrightarrow{g}w$
gives a rainbow path from $y$ to $V(Q)$ using only
colours in $R\cup\{g\}$, a contradiction.

By \eqref{growth},
$|N_R^+[\{y\}]|\ge |R|+1$, and hence
\(
|\{w,p_j\}\cup N_R^+[\{y\}]|+|\{p_i,t\}|+|R|
\ge 2|R|+5\ge 2s+1>n.
\)
By \eqref{eq:separation}, choose a shortest
$R$-rainbow path from
$\{w,p_j\}\cup N_R^+[\{y\}]$ to $\{p_i,t\}$.
If it starts at $p_j$, add $wp_j$ from $Q$.
If it starts at $v\in N_R^+[\{y\}]$, add
$w\xrightarrow{g}v$.
If it ends at $p_i$, add $p_it$ from $Q$.
The arcs of $Q$ retain their colours.
The resulting $(w,t)$-path uses no colour in $D$.
Add $y\to w$ at the beginning if $y$ is not on the path
and $t\to u$ at the end if $u$ is not on the path,
using distinct colours of $D$. This gives a covering path,
a contradiction.

It remains to consider $f\notin M$. Since every arc between levels in a colour of $D$ is backward, $f\in J\setminus(M\cup D)$, so $3\le p<|J\setminus D|\le4$ and $p=3$.
Replace $P[p_\alpha,p_\beta]$ by $v\xrightarrow{f}v'$, starting
at $v$ if $\alpha=0$ and ending at $v'$ if $\beta=m$.
If the deleted subpath contains an exceptional arc, it contains at least two arcs because $c_k\in S$. The new path then belongs to $\mathcal P$ by~\partref{part:ordmin} but omits $p_{\alpha+1}$, a contradiction.
Thus the new path has four exceptional arcs. Apply Lemma~\ref{obs:ends}\partref{p:drop} with $i$ chosen to omit an arc coloured in $L(P)$. By~\partref{part:ordmin} the resulting path retains all three other exceptional arcs, including $v\xrightarrow{f}v'$. The common internal order places this arc at position $k$.

We may therefore assume that every coloured arc crossing $k\in K$ occurs at position $k$ on a member of $\mathcal P$. In particular its tail lies in $V_{k-1}$ and its head in $V_k$, as required in Lemma~\ref{lem:exchange}\partref{part:count}.

By strong rainbow connectivity, take a shortest rainbow $(w,t)$-path $Q$. It uses a colour of $D$. Otherwise, add $y\to w$ at the beginning if $y\notin V(Q)$
and $t\to u$ at the end if $u\notin V(Q)$, using distinct
colours of $D$ to obtain a covering path.
Every arc of $Q$ coloured in $D$ is backward between levels, since neither $yw$ nor $tu$ occurs on $Q$.
Two consecutive such arcs admit a shortcut in the colour of the first, contrary to minimality.
Since $|K|\ge s$, two or more arcs in $D$ would give $e(Q)\ge |K|+5\ge n-1$ by Lemma~\ref{lem:exchange}\partref{part:count}, making $Q$ a covering path.
Hence $|\col(Q)\cap D|=1$.
If $y$ or $u$ belongs to $V(Q)$, at most one additional arc in a colour of $D\setminus\col(Q)$ completes a covering path.
Therefore $Q$ omits both, $w\ne y$, and
\[
s+3\le |K|+3\le e(Q)\le n-3=s+3.
\]
Thus $|K|=s$, $e(Q)=s+3$, and in every path of $\mathcal P$ the strong colours occur precisely at the positions in $K$.
Fix $P\in\mathcal P$ and put $M=\col(P)$. For $k\in K$, the unique forward crossing of $k$ on $Q$ occurs with its colour $f$ at position $k$ of some member of $\mathcal P$. Hence $f\in S\subseteq M$. Since also $c_k\in S$ on $P$, the construction for $f=c_l$ (including $l=k$) gives such a member in $\TT_M$ unless the lemma already holds.
By equality in~\eqref{count:back}, the three remaining arcs of $Q$ are its $D$-coloured arc and its two neighbours.

Suppose that $Z=\{t\}$.
Every $P\in\mathcal P$ contains $u$ by
Lemma~\ref{lem:span}.
If $P$ starts at $w$, adding $y\to w$ in a colour
of $D$ gives a covering path.
Hence every $P\in\mathcal P$ starts at $y$.
If the first arc of $Q$ crossed a position in $K$, it would occur as the first arc of a member of $\mathcal P$ starting at $w$, which is impossible.
The block of three arcs containing the backward arc therefore begins at $w$. Since $e(Q)>3$, the last arc crosses a position in $K$ and must be $p_{m-1}\to t$.
Since $u\notin V(Q)$, we have $p_{m-1}\ne u$.
As all paths in $\mathcal P$ have the same order
of internal vertices, none ends with $ut$.
Hence the lemma holds if $Z=\{t\}$.

Suppose that $Z=X$. Since $V(Q)=V\setminus\{y,u\}$,
$Q$ contains exactly one vertex of each $V_i$.
Outside the three consecutive arcs, every arc
of $Q$ is from $V_{k-1}$ to $V_k$ for some $k\in K$.
If this block starts in $V_a$, the prefix visits levels $0,\ldots,a$ in order. The suffix has $m-a-3$ arcs, each increasing the level by one, so it starts in $V_{a+3}$. Only levels $a+1,a+2$ remain for the two internal vertices of this subpath. The backward arc forces the order $a,a+2,a+1,a+3$.
Neither forward arc of the block can cross a position in $K$, since each skips a level. Thus $P[p_a,p_{a+2}]$ and $P[p_{a+1},p_{a+3}]$ each use two exceptional colours.
If the first forward arc had a colour outside $M\cup D$, we could replace $P[p_a,p_{a+2}]$ by that arc and reduce the number of exceptional colours by one. The second forward arc would allow the same replacement on $P[p_{a+1},p_{a+3}]$. Both reductions contradict~\partref{part:ordmin}.
Thus $\col(Q)\subseteq M\cup\{d\}$, where $d$
is the unique colour of $Q$ in $D$. Every $P'\in\mathcal P$ in $\TT_M$ satisfies
$\col(P')=M$ by Lemma~\ref{lem:span}.
Applying~\partref{part:ordchange} to $P'$ and $Q$
shows that $P'$ starts at $y$ and ends at $u$.
A crossing at a position in $K$ can be realised on such a $P'$ with its colour unchanged. The first and last arcs of $Q$ cannot be such crossings, since $Q$ starts at $w$ and ends at $t$. They would both lie in the same block of three consecutive arcs, whereas $e(Q)=s+3>3$. This excludes $Z=X$ and proves the lemma.
\end{proof}

We first construct a covering path when $|Y|=1$ or when $A=F$ and both sets have size three.

\begin{lemma}\label{lem:singlehex}
If $|Y|=1$, or if $|Y|=2$, $A=F$ and $|A|=3$, then some rainbow path satisfies~\eqref{eq:goal}.
\end{lemma}
\begin{proof}
Suppose otherwise. If $|Y|=1$, set $w=y$ and,
without loss of generality, assume $|A|\ge|B|$.
Let $r=4-|Y|$, so $p=r+1$ for $Z=X$.
Consider paths $P$ with
\begin{equation}\label{eq:bounds}
 |L(P)\cap A|\le r,\qquad |L(P)\cap B|\le r.
\end{equation}

\begin{claim}\label{lem:aligned}
We have $|A|=|B|=3$.
There exist rainbow $(y,x)$-paths and $(w,z)$-paths
satisfying~\eqref{eq:bounds}.
Every such path $P$ is a $(Y,X)$-path with
$S\subseteq\col(P)$.
For such a $(y,x)$-path $P$, we have
$|L(P)\cap A|=r$ and $|L(P)\cap B|\le1$.
For such a $(w,z)$-path $P$, we have
$|L(P)\cap B|=r$ and $|L(P)\cap A|\le1$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{lem:aligned}]
Suppose $|Y|=2$, so $A=F$ and $B=G$.
By~\eqref{eq:extend}, any rainbow $(y,x)$-path $P$ uses at least two colours of $A$. If it uses exactly two, it omits both $w$ and $z$, since the remaining colour of $A$ would suffice to add either missing vertex.
Every rainbow $(y,z)$-path or $(w,x)$-path uses all of $A$ or all of $B$. Indeed, one unused colour from each of the disjoint sets $A,B$ would suffice to complete a covering path.

Suppose $P$ uses exactly two colours from each of $A,B$. Then $P$ omits $w,z$, so Lemma~\ref{lem:fourlimit}\partref{part:change} gives a rainbow $(y,z)$-path using only exceptional colours from $L(P)$. This path uses neither all of $A$ nor all of $B$, a contradiction.
Thus a $(y,x)$-path satisfying~\eqref{eq:bounds} uses exactly two colours of $A$ and at most one of $B$. Interchanging $y,w$ and $x,z$ gives the assertion for $(w,z)$-paths with $A,B$ interchanged.

If $|Y|=1$ and $|A|=3$, strong rainbow connectivity gives paths from $y$ to $x$ and $z$.
Every rainbow $(y,x)$-path $P$ omits $z$ and, by~\eqref{eq:extend} and Lemma~\ref{lem:fourlimit}\partref{part:four}, uses all three colours of $A$ and at most one of $B$.
Interchanging $x,z$ gives the analogous conclusion for $(w,z)$-paths (here $w=y$).

It remains to prove existence when $|Y|=2$ or when $|Y|=1$ and $|A|=4$. In both cases $|A|=p=r+1$.
Suppose no rainbow $(y,x)$-path uses exactly $r$ colours of $A$ and at most one of $B$.
Then every $(Y,X)$-path using at most one colour of $B$ uses all of $A$.
For ends $y,x$ this follows from the supposition and~\eqref{eq:extend}. When $w\ne y$ and the ordered pair of ends is $(y,z)$ or $(w,x)$, omitting a colour of $A$ would leave distinct colours for both extensions. Ends $w,z$ are impossible, since they require at least two colours of $B$ when $w\ne y$, and all of $B$ when $w=y$.

In fact no $(Y,X)$-path uses exactly one colour $d$ of $B$. Its exceptional set would be $A\cup\{d\}$, of size $p+1$. In Lemma~\ref{obs:ends}\partref{p:drop}, choose $i$ so that the $(i+1)$st exceptional arc has its colour in $A$. The resulting path omits that colour and uses at most one colour of $B$, a contradiction.

By Lemma~\ref{lem:fourlimit}\partref{part:four}, there is a rainbow $(y,x)$-path $Q$ with $|L(Q)|\le4$.
If $|Y|=1$, it uses all four colours of $A$. If $|Y|=2$, it uses at least two colours of $A$ and cannot use two from each set. Thus $Q$ uses at most one colour of $B$.
Any $(Y,X)$-subpath of $Q$ therefore has exceptional set $A$.

Apply Lemma~\ref{thm:order} with $Z=X$, $t=z$, $u=x$ and $D=B$. The minimum in~\partref{part:ordmin} is $|A|=p$, and~\partref{part:ordchange} holds vacuously because no $(Y,X)$-path uses exactly one colour of $B$. Also $B\subseteq C(\arc{zx})$, and if $|Y|=2$ then $B=G$ has size three. The conclusion $Z=\{z\}$ contradicts $Z=X$.

Hence there is a $(y,x)$-path $P$ with $|L(P)\cap A|=r$ and $|L(P)\cap B|\le1$. This rules out $|Y|=1$, $|A|=4$, since then~\eqref{eq:extend} requires all four colours of $A$. Thus $|A|=|B|=3$. When $|Y|=2$, interchanging $y,w$ and $x,z$ gives the required $(w,z)$-path.

We now show that the paths in the claim use every colour of $S$.
Let $P$ be a rainbow $(y,x)$-path
satisfying~\eqref{eq:bounds}.
Set $R=S\setminus\col(P)$, $h=|R|$,
$B'=B\setminus L(P)$ and $b=|L(P)\cap B|\le1$.
Let $\arc{u_1v_1},\ldots,\arc{u_rv_r}$ be the
arcs of $P$ coloured in $A$, in their order on $P$,
and set $U_i=V(P[y,u_i])$ for $i\in[r]$. For each $i\in[r]$, there is no
$(R\cup B')$-rainbow path from $U_i$ to
$V(P)\setminus U_i$.
Otherwise, joining such a path from $u$ to $v$
with $P[y,u]$ and $P[v,x]$ gives a rainbow walk
from $y$ to $x$ using at most $r-1$ colours in $A$,
since the colour of $\arc{u_iv_i}$ is not used.
Deleting closed subwalks gives a rainbow path,
contrary to~\eqref{eq:extend}.

For each $i\in[r]$, let
\(
D_i=\{v\in V\setminus V(P):
C(\arc{uv})\cap B'\ne\varnothing
\text{ for some }u\in U_i\}
\) and $D_{r+1}=V\setminus(V(P)\cup\{z\})$.
We show that
\begin{equation}\label{eq:layers}
N_R^+[U_i\cup D_i]\subseteq U_i\cup D_{i+1}
\qquad(i\in[r]).
\end{equation}

Let $v\in N_R^+[U_i\cup D_i]\setminus U_i$.
We first show that $v\notin V(P)$.
Choose an $R$-rainbow path from $U_i\cup D_i$ to $v$.
If it starts in $D_i$, add an arc from $U_i$ to its
first vertex in a colour of $B'$, which exists by the definition of $D_i$.
We obtain a rainbow walk from $U_i$ to $v$ using colours
in $R$ and at most one in $B'$.
If $v\in V(P)$, deleting closed subwalks gives a
$(R\cup B')$-rainbow path from $U_i$ to $V(P)\setminus U_i$,
contrary to the preceding conclusion. Thus $v\notin V(P)$.
If $v\notin D_{i+1}$ and $i<r$, every colour of $B'$ gives $v\to u_{i+1}$, as $u_{i+1}\in U_{i+1}$.
If $v\notin D_{r+1}$ and $i=r$, then $v=z$ and every colour of $B'$ gives $z\to x$.
In either case, since $|B'|\ge2$, add this arc in an
unused colour of $B'$. Deleting closed subwalks gives
an $(R\cup B')$-rainbow path from $U_i$ to
$V(P)\setminus U_i$, a contradiction. This proves~\eqref{eq:layers}.

Since $x\notin U_i\cup D_{i+1}$, \eqref{eq:layers} gives
$N_R^+[U_i\cup D_i]\ne V$. By~\eqref{growth} and~\eqref{eq:layers},
\[
|U_i|+|D_i|+h\le |N_R^+[U_i\cup D_i]|\le |U_i|+|D_{i+1}|.
\]
Thus $|D_{i+1}|\ge|D_i|+h$.

If $|Y|=2$, then $N_R^+[\{w\}]\subseteq D_1$. Indeed, take an $R$-rainbow path from $w$ to $v\notin D_1$. If $v\in V(P)$, add $P[v,x]$ at the end.
Otherwise $y\in U_1$ gives $B'\subseteq C(\arc{vy})$,
so add $v\to y$ in a colour of $B'$ followed by $P$. Deleting closed subwalks gives a $(w,x)$-path using at most two colours from each of $A,B$, contrary to~\eqref{eq:extend}. Hence $|D_1|\ge h+1$ by~\eqref{growth}.

Since $e(P)=s-h+r+b$, we obtain
\[
h+4-r-b=n-|V(P)|-1=|D_{r+1}|\ge |D_1|+rh\ge (|Y|-1)(h+1)+rh.
\]
Substituting $r=4-|Y|$ gives $2h+b\le1$, so $h=0$ and $S\subseteq\col(P)$. Interchanging $x,z$ and $A,B$, and also $y,w$ when distinct, proves the claim for $(w,z)$-paths.
\end{proof}

Choose shortest rainbow paths $P$ from $y$ to $x$
and $Q$ from $w$ to $z$ satisfying~\eqref{eq:bounds}.
By Claim~\ref{lem:aligned}, we have
$e(P),e(Q)\in\{s+r,s+r+1\}$.
Call a path of length $s+r$ short and one of length
$s+r+1$ long.
Write $P=p_0\cdots p_m$, where $p_0=y$, $p_m=x$
and $c_i$ is the colour of $\arc{p_{i-1}p_i}$ on $P$.
If $P$ is long, let $h$ be the unique index with
$c_h\in B$. Among all shortest choices for $P$,
maximize $|B\cap C(\arc{p_{h-1}p_h})|$.
Similarly, if $Q$ is long, maximize
$|A\cap C(\arc{uv})|$, where $\arc{uv}$ is the unique
arc of $Q$ coloured in $A$.

Place $z=p_{m+1}$ after $x$ and, if $w\ne y$, place $w=p_{-1}$ before $y$.
By Claim~\ref{lem:aligned}, $V(P)\cap(X\cup Y)=\{y,x\}$. Its extended order therefore contains $m+|Y|+1$ vertices. Since $s=n-6$ and $r=4-|Y|$, this is $n$ for long $P$ and $n-1$ for short $P$. In the latter case let $t$ be the unique missing vertex.

In this order a jump is an arc $p_a\to p_b$ with $b\ge a+2$. It crosses position $k\in[m]$ if $a<k\le b$. Call $k$ strong if $c_k\in S$.
For the exchange in Lemma~\ref{lem:exchange}\partref{part:exchange}, take $V_0=Y$, $V_m=X$ and $V_i=\{p_i\}$ for $1\le i<m$.
Thus $p_{m-1}\to z$ and, when $w\ne y$, $w\to p_1$ are jumps in the extended order even though they join consecutive levels.

\begin{claim}\label{cl:crossings}
	If $P$ is long, then every jump $\arc{p_ap_b}$
	across a strong position satisfies $a=h-1$ or $b=h$.
	If $P$ is short, then at most one arc of $Q$ with
	both end-vertices in the extended order is a jump
	across a strong position.
\end{claim}

\begin{proof}[Proof of the claim]
	Let $P'$ be a rainbow $(Y,X)$-path satisfying
	\eqref{eq:bounds} with $|L(P')\cap B|\le2$.
	If $w=y$, then $P'$ ends at $x$, since every
	$(y,z)$-path uses all three colours of $B$
	by~\eqref{eq:extend}.
	If $w\ne y$, then $r=2$, so both
	$A\setminus L(P')$ and $B\setminus L(P')$
	are nonempty.
	Since $A=F$ and $B=G$, \eqref{eq:extend}
	excludes both $(y,z)$-paths and $(w,x)$-paths.
	Thus $P'$ has ends $y,x$ or $w,z$.
	In the latter case, $w\ne y$ and
	Claim~\ref{lem:aligned} gives
	$|L(P')\cap B|=2$ and $e(P')\ge s>4$.
	
	When replacing $P[p_a,p_b]$ by a path from
	$V_a$ to $V_b$, we take its first vertex as
	the new first vertex if $a=0$ and its last
	vertex as the new last vertex if $b=m$.
	If a single replacement of length at most two
	gives a path $P'$ as above, its ends remain
	unchanged. Otherwise both ends must change,
	so the whole path $P$ is replaced and
	$e(P')\le2$, a contradiction.
	
	Fix $g\in B\setminus L(P)$.
	Since $B=J\cap C(\arc{zx})$, we have
	$zx\in E(T_g)$.
	If $w\ne y$, then $B=G=J\cap C(\arc{yw})$
	also gives $yw\in E(T_g)$.
	Suppose that $p_{i-1}p_i\in E(T_g)$ with
	$c_i\notin B$.
	Changing $c_i$ to $g$ gives a rainbow path
	satisfying~\eqref{eq:bounds} that omits a colour
	of $S$ or uses fewer than $r$ colours of $A$,
	contrary to Claim~\ref{lem:aligned}.
	Suppose that $T_g$ contains a jump
	$p_\alpha\to p_\beta$.
	Replace the corresponding subpath of $P$ by
	$p_\alpha\xrightarrow{g}p_\beta$ to obtain $P'$.
	Since $g\in B\setminus L(P)$, the resulting path
	is rainbow and satisfies
	$|L(P')\cap A|\le r$ and $|L(P')\cap B|\le2\le r$.
	By the preceding argument, $P'$ has the same ends
	as $P$. Thus $0\le\alpha<\beta\le m$.
	Since $\beta\ge\alpha+2$, we have
	$e(P')<e(P)$, a contradiction to the choice of $P$. Hence every arc of $T_g$ between vertices in the
	extended order is backward, except possibly
	$p_{h-1}\to p_h$ when $P$ is long.
	
	Fix a jump $p_\alpha\xrightarrow{d}p_\beta$
	across a strong position $k$.
	If $d\in\col(P)$, let $l$ satisfy $d=c_l$.
	Then $l\notin(\alpha,\beta]$, since otherwise
	replacing the corresponding subpath by the jump
	would give a shorter rainbow path satisfying
	\eqref{eq:bounds} with the same ends.	If $d\notin\col(P)$, then $d\in A\setminus L(P)$,
	since $S\subseteq\col(P)$ and no $T_g$ with
	$g\in B\setminus L(P)$ contains a jump.
	Hence $r=2$.
	If $c_i\in A$ for some $i\in(\alpha,\beta]$,
	the same replacement would shorten $P$
	without violating~\eqref{eq:bounds}.
	Thus $c_i\notin A$ for every $i\in(\alpha,\beta]$.
	In this case the following argument applies to
	each of the two indices $l$ with $c_l\in A$.
	
Consider a path $R$ from $V_a$ to $V_b$ with
$a<l\le b$.
If $P$ is long, require $R$ to be an arc of $T_{c_k}$.
If $P$ is short, allow $R$ to be either an arc of
$T_{c_k}$ or a rainbow path of length two through $t$
using colour $c_k$ and one colour of $B$.
	
	We first show that $R$ cannot cross position $k$.
	Otherwise, replacing $P[p_a,p_b]$ by $R$
	gives a rainbow path satisfying~\eqref{eq:bounds},
	since $c_k$ is removed and, for short $P$,
	every colour of $B$ is unused.
	The ends remain unchanged.
	Since $k\ne l$, at least two arcs are removed.
	If $P$ is long, the replacement shortens $P$.
	If $P$ is short, at least two colours of $S\cup A$
	are removed, whereas $R$ uses only one colour
	of $S\cup A$, contrary to Claim~\ref{lem:aligned}.
	
	Suppose that such a path $R$ exists.
	Denote the jump and $R$ by $R_1,R_2$ in
	increasing order of the positions they cross,
	and use the indices $a,i,j,b$ in
	\eqref{eq:jump-indices}.
	We show that $P$ is long and
	$i=h-1$, $j=h$.	The jump and $R$ use distinct colours.
	The jump shares at most the colour $c_l$ with
	$P$, whereas $R$ shares only the colour $c_k$
	with $P$.
	Moreover, $e(R_1)+e(R_2)\le3$, and the only
	possible internal vertex of these two paths is
	$t$, which lies outside $\bigcup_{q=0}^m V_q$.
	
	Suppose, to the contrary, that $P$ is short
	or that $P$ is long and $(i,j)\ne(h-1,h)$.
	If $j>i$, choose a colour $g\in B$ unused on
	$P,R_1,R_2$.
	Such a colour exists since $|B|=3$ and these
	paths together use at most two colours of $B$.
	By the preceding conclusion about $T_g$ and
	our supposition, $p_jp_i\in E(T_g)$.
	Thus Lemma~\ref{lem:exchange}\partref{part:exchange}
	gives a rainbow $(Y,X)$-path $P'$.
	
	We have $|L(P')\cap A|\le r$, since any new
	colour $d\in A\setminus L(P)$ replaces
	$c_l\in A$.
	Also $|L(P')\cap B|\le2$, since $R$ can use
	a colour of $B$ only when $P$ is short and
	the jump uses no new colour of $B$.
	Thus $P'$ satisfies~\eqref{eq:bounds}.	If the ends change, then $P'$ starts at
	$w\ne y$ and ends at $z$.
	In particular, $|L(P')\cap B|=2$.
	This requires $j>i$, since without the arc
	$p_jp_i$ at most one colour of $B$ is used.
	Moreover, changing both ends requires $a=0$
	and $b=m$.
	Hence $P'$ consists of $R_1$, the arc $p_jp_i$
	and $R_2$, so $e(P')\le4$, a contradiction.
	Therefore $P'$ starts at $y$ and ends at $x$.
	
	If $j\le i$, at least three arcs of $P$ are
	removed, since one of $R_1,R_2$ is a jump
	and the ends remain unchanged.
	If $j>i$, then $b-a\ge3$ by
	\eqref{eq:jump-indices}, so again at least
	three arcs are removed.
	
	If $P$ is short, all its arcs have colours
	in $S\cup A$.
	The new arcs use at most two colours in
	$S\cup A$, since the arc $p_jp_i$, when used,
	has colour $g\in B$.
	Thus $P'$ uses fewer than $s+r$ colours
	in $S\cup A$, contrary to Claim~\ref{lem:aligned}.	Hence $P$ is long and both $R_1,R_2$ have
	length one.
	By the minimality of $e(P)$, we must have
	$j>i$ and $b-a=3$.
	By~\eqref{eq:jump-indices}, $i=a+1$ and
	$j=a+2$, and the two positions $k,l$ are
	$a+1$ and $a+3$ in some order.
	
	Since $p_jp_i$ has colour $g\in B$ and
	$|L(P')\cap B|\le1$ by Claim~\ref{lem:aligned},
	the original arc $p_{h-1}p_h$ must be removed
	and its colour cannot be used on $R_1$ or $R_2$.
	We have $h\ne k$ since $c_k\in S$.
	Also $h\ne l$, since either $d=c_l$ or
	$c_l\in A$.
	Consequently, $h=a+2=j$ and $i=h-1$,
	contrary to our supposition. Thus the existence of $R$ implies that $P$
	is long and $i=h-1$, $j=h$.
	
	If $P$ is long, then
	$\bigcup_{i=0}^m V_i=V$.
	Since $T_{c_k}$ is strong, it contains an arc
	crossing position $l$.
	Thus $R$ exists.
	As $R_1$ ends at $p_h$ and $R_2$ starts at
	$p_{h-1}$, the jump satisfies $\beta=h$
	or $\alpha=h-1$. Now suppose that $P$ is short.
	Let
	\(
	L_l=\bigcup_{i=0}^{l-1}V_i
	\)
	and
	\(
	R_l=\bigcup_{i=l}^{m}V_i.
	\)
	By the preceding conclusion, there is no arc
	of $T_{c_k}$ from $L_l$ to $R_l$ and no
	two-arc path from $L_l$ to $R_l$ through $t$
	using $c_k$ and a colour of $B$.
	
	Since $T_{c_k}$ is strong and
	$V=L_l\mathbin{\dot\cup}R_l
	\mathbin{\dot\cup}\{t\}$,
	there is an arc of $T_{c_k}$ from $L_l$ to $t$
	and an arc from $t$ to $R_l$.
	For every $g\in B$, an arc of $T_g$ from $L_l$
	to $t$ or from $t$ to $R_l$ would give one
	of the excluded two-arc paths.
	Hence
	\begin{equation}\label{eq:slot}
		R_l\allto t\allto L_l
		\quad\text{in every }T_g\text{ with }g\in B.
	\end{equation}
	Since
	\(
	L_l=\{v\in V\setminus\{t\}:
	B\subseteq C(\arc{tv})\},
	\)
	the index $l$ is uniquely determined.
	
	If $d\in A\setminus L(P)$, both indices $l$
	with $c_l\in A$ satisfy~\eqref{eq:slot},
	a contradiction.
	Thus every jump across a strong position
	has colour $c_l$.
	Since $Q$ is rainbow, at most one such arc
	belongs to $E(Q)$.
\end{proof}

\begin{claim}\label{cl:back}
No two consecutive arcs of $Q$ have their colours in $B$.
If $p_j\xrightarrow{d}p_i$ is an arc of $Q$ with $d\in B$,
then $j>i$.
If $P$ is long, then $B\subseteq C(\arc{p_jp_i})$ for all $i<j$ in the extended order with $(i,j)\ne(h-1,h)$.
\end{claim}
\begin{proof}[Proof of the claim]
Suppose $P$ is short.
We first exclude a $B$-rainbow path $p_i t p_j$ with $i<j$ in the extended order.
If $p_i\in V_a$ and $p_j\in V_b$ with $a<b$, replace $P[p_a,p_b]$ by $p_i t p_j$. The resulting path satisfies~\eqref{eq:bounds} and uses two colours of $B$. As proved in Claim~\ref{cl:crossings}, a single replacement of length two under these bounds preserves both ends. This contradicts Claim~\ref{lem:aligned}, since a $(y,x)$-path satisfying~\eqref{eq:bounds} uses at most one colour of $B$.
Within one level the only possibilities are $wty$ for $w\ne y$ and $xtz$.
In the first case add $wty$ at the beginning of $P$
and $x\to z$ at the end in the unused colour of $A$.
In the second case add $xtz$ at the end of $P$ and,
if $w\ne y$, add $w\to y$ at the beginning in the
unused colour of $A=F$.
These are covering paths, since $P$ is short and uses no colour of $B$, and $r=2$ whenever $w\ne y$.

Suppose $a\xrightarrow{d}b\xrightarrow{f}c$ occurs on $Q$ with $d,f\in B$.
Then $\{d,f\}\subseteq C(\arc{ca})$ by the minimality of $e(Q)$.
Since $T_d$ and $T_f$ orient all pairs in the extended order backward, $t\in\{a,b,c\}$.
The arc of the triangle $abca$ with both ends different from $t$ is backward. The other two arcs thus form a path from an earlier vertex to a later one through $t$. They can be coloured distinctly from $\{d,f\}$, since $c\to a$ admits both colours. This gives the forbidden $B$-rainbow path.

For long $P$, some jump of $Q$ crosses a strong position.
Otherwise $Q$ crosses each of the $s$ strong positions between consecutive vertices.
If $p_{h-1}\xrightarrow{d}p_h$ is an arc of $Q$ with $d\in B$,
change the colour of $p_{h-1}p_h$ on $P$ to $d$.
At least $r-1$ arcs of $Q$ now have colours in $B$ unused on $P$ and are backward.
Two consecutive such arcs decrease the index by at least two in total. The possible exception $\arc{p_{h-1}p_h}$ therefore cannot obstruct a shortcut in the first colour.
By~\eqref{count:back}, $s+2(r-1)+1\le e(Q)\le s+r+1$.
Thus $r=2$, $e(Q)=s+3$, and only a backward arc and its two neighbours remain besides the $s$ crossings.
As $y,x\notin V(Q)$, neither the first nor the last arc is such a crossing.
The first and last arcs cannot lie in a block of three consecutive arcs since $e(Q)=s+3>3$.

By Claim~\ref{cl:crossings}, the jump has head $p_h$ or tail $p_{h-1}$.
Thus $Q$ cannot use $p_{h-1}\to p_h$.
If $|B\cap C(\arc{p_{h-1}p_h})|=1$, then $|B\cap C(\arc{p_hp_{h-1}})|=2$.
In the exchange in Claim~\ref{cl:crossings}, $i=h-1$ and $j=h$. The removed segment contains the three distinct positions $k,l,h$, so the exchange replaces at least three arcs by three. Neither crossing uses the colour $c_h$, since the jump crosses $h$ and the other crossing uses $c_k\in S$. Thus either reverse colour gives a $(y,x)$-path $P'$ satisfying~\eqref{eq:bounds} with $e(P')\le e(P)$.
Minimality gives equality, but $P'$ has two choices on its unique arc coloured in $B$, contradicting the choice of $P$.
Thus for each $d\in B$ we can recolour $p_{h-1}\to p_h$ to leave $d$ unused on $P$.
Applying the backward-orientation argument in the proof of Claim~\ref{cl:crossings} to each such recolouring, all $T_d$ with $d\in B$ orient every other pair backward.
Consequently every arc of $Q$ in $B$ is backward.
For $p_j\xrightarrow{d}p_i\xrightarrow{f}p_a$ on $Q$ with $d,f\in B$, we have $j-a\ge2$, so $p_j\xrightarrow{d}p_a$ shortens $Q$.
\end{proof}

Suppose $P$ or $Q$ is short, say $P$.
Let $Q'$ be the sequence obtained from $Q$ by omitting $t$ if $t\in V(Q)$.
Call consecutive vertices of $Q'$ a step.
The step replacing the two arcs through $t$, if present, need not be an arc of $\TT$.
By Claim~\ref{cl:back}, at most one arc of $Q$ coloured in $B$ is incident with $t$, so at least $r-1$ remain in $Q'$.
For each such arc $p_v\to p_a$ we have $1\le a<v\le m-1$, since the arc is backward, $x\notin V(Q)$ and $y\notin V(Q)$ if $w\ne y$.
Let $p_i,p_j$ immediately precede $p_v$ and follow $p_a$ in $Q'$.
If $i>a$, then $p_i\to p_a$ in the colour of $p_v\to p_a$ shortens $Q$, even if $Q[p_i,p_v]$ contains $t$.
Likewise $j<v$ gives the shortcut $p_v\to p_j$.
Thus $i<a<v<j$.

At least one of $(p_i,p_v),(p_a,p_j)$ is an arc of $Q$.
It crosses $a,a+1$ or $v,v+1$, respectively.
At least one of these two positions is strong, since $P$ is short and Claim~\ref{cl:back} with $P,Q$ interchanged excludes consecutive arcs of $P$ coloured in $A$.
Thus~\eqref{eq:slot} holds.
Inserting $t$ between $p_{l-1}$ and $p_l$ makes every arc of $T_d$ backward in the full order for each $d\in B$.
Since $w,z$ are first and last in this order, neither the first nor the last arc of $Q$ is coloured in $B$.
For long $P$ this follows from Claim~\ref{cl:back}.
Interchanging $P,Q$ gives $c_1,c_m\notin A$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.96cm,y=1cm,>=Stealth,font=\small,
 vertex/.style={circle,draw=deepblue,fill=white,minimum size=8.2mm,inner sep=1pt},
 jump/.style={->,line width=1.1pt,c0},
 back/.style={->,line width=1.25pt,c1}]
\foreach \i/\v in {0/w,1/{p_1},2/{p_2},3/{p_3},4/{p_4},5/{p_5},6/z}
   \node[vertex] (p\i) at (\i,0) {$\v$};
\foreach \i/\j in {0/1,2/3,4/5}
   \draw[black!32,densely dotted] (p\i)--(p\j);
\draw[jump] (p0) to[bend left=52] node[above] {$1$} (p2);
\draw[jump] (p1) to[bend right=44] node[below] {$2$} (p4);
\draw[jump] (p3) to[bend left=52] node[above] {$3$} (p5);
\draw[back] (p2)--node[above] {$B$} (p1);
\draw[back] (p4)--node[above] {$B$} (p3);
\draw[->,deepblue,thick] (p5)--(p6);
\end{tikzpicture}
\caption{Two backward arcs in $B$ force jumps in three different parts of $Q$. The vertices follow the extended order of $P$.}\label{fig:hexsteps}
\end{figure}

For short $P$ we have $c_1,c_m\in S$, and no two consecutive positions are coloured in $A$.
Thus every jump in $Q'$ crosses a strong position, even if it skips only $y$ or $x$.
By Claim~\ref{cl:crossings}, $Q'$ has at most two jumps, including the possible step through $t$.
If $r=3$, at least two nonconsecutive backward arcs coloured in $B$ remain in $Q'$ and their neighbouring steps give at least three jumps.
If $r=2$, the first and last steps of $Q'$ jump over $y$ and $x$, respectively.
A backward arc coloured in $B$ has two neighbouring jumps
and cannot be adjacent to both end steps, since $Q'$ has at least
$s+1>3$ steps. Thus there are at least three jumps also when $r=2$.
This contradicts the bound of two jumps in either case.
Hence both paths are long.
List the arcs of $Q$ coloured in $B$ as $p_{v_i}\to p_{a_i}$ in order.
We have $v_1<\cdots<v_r$.
Otherwise $a_{i+1}<v_{i+1}<v_i$ for some $i\in[r-1]$.
As $v_i-a_{i+1}\ge2$, Claim~\ref{cl:back} allows us to replace $Q[p_{v_i},p_{a_{i+1}}]$ by $p_{v_i}\to p_{a_{i+1}}$ in the colour of $p_{v_i}\to p_{a_i}$.
This contradicts the minimality of $e(Q)$.
Each of $Q[w,p_{v_1}]$, $Q[p_{a_i},p_{v_{i+1}}]$ for $i\in[r-1]$ and $Q[p_{a_r},z]$ contains a jump.
Indeed, these subpaths pass over $p_{a_1}$, $p_{v_i}$ and $p_{v_r}$, respectively, without visiting them (Figure~\ref{fig:hexsteps}).
Thus at least $r+1$ distinct jumps skip internal vertices of $P$.

By Claim~\ref{cl:back} with $P,Q$ interchanged, no two
consecutive arcs of $P$ are coloured in $A$.
Each of the $r+1$ jumps crosses two consecutive
positions. Thus it crosses $h$ or a strong position.
In the latter case Claim~\ref{cl:crossings} implies that
it also crosses $h$.
For the jump across a strong position in Claim~\ref{cl:back}, \eqref{eq:jump-indices} with $i=h-1,j=h$ gives $1<h<m$.
Thus $c_m\in S$, since $c_m\notin A$.
As $x\notin V(Q)$, the last arc of $Q$ jumps across $m$, so Claim~\ref{cl:crossings} forces it to be $p_{h-1}\to z$.
Since $Q$ is long, every vertex occurs in its extended order.
As $p_{h-1}z$ is the last arc of $Q$, only $z$ and $x$
follow $p_{h-1}$ in the extended order of $Q$.
Consequently $p_{h-2}$ precedes $p_{h-1}$ in this order.
By Claim~\ref{cl:back} with $P,Q$ interchanged, $c_{h-1}\notin A$, so $c_{h-1}\in S$.
A jump $p_i\to p_j$ across $h$ satisfies $i<h\le j$.
If $i<h-1$, then the jump crosses $h-1$, so $j=h$ by Claim~\ref{cl:crossings}.
Thus every such jump has tail $p_{h-1}$ or head $p_h$. As $Q$ is a path, at most two jumps cross $h$, contrary to $r+1\ge3$.
\end{proof}

We now treat all pairs $X,Y$ satisfying the colour conditions in Lemma~\ref{prop:six}\partref{part:pairs}.

\begin{lemma}\label{lem:pairhex}
If $|X|=|Y|=2$ and the two pairs satisfy Lemma~\ref{prop:six}\partref{part:pairs}, then some rainbow path satisfies~\eqref{eq:goal}.
\end{lemma}
\begin{proof}
Suppose otherwise.
Label $X=\{x,z\}$ and $Y=\{y,w\}$ so that $|A|\ge|B|$ and $|F|\ge|G|$.
Replacing $(\TT,y,w,x,z)$ by $(\overleftarrow{\TT},x,z,y,w)$ sends $(A,B,F,G)$ to $(F,G,A,B)$.
Thus we may assume $|A|\ge|F|$.

\begin{claim}\label{lem:bothstarts}
Suppose $|A|=4$, $A\cap F\ne\varnothing$ and $A\cap G\ne\varnothing$.
Choose a path $P$ from $Y$ to $x$ with $Y\subseteq V(P)$, minimizing $e(P[u,v])$, where $u,v$ are the vertices of $Y$ in order on $P$.
Then $L(P)=A$ and $B\subseteq C(\arc{vu})$.
\end{claim}
\begin{proof}[Proof of the claim]
Apply Lemma~\ref{lem:singlehex} in $\overleftarrow{\TT}$ with start $x$ and targets $Y$, and reverse the resulting path.
Thus $P$ exists.
We have $z\notin V(P)$ and $A\subseteq L(P)$, since otherwise $P$ or an extension by $x\to z$ satisfies~\eqref{eq:goal}.

For every $a\in V(P)$ there is a path $P_a$ from $Y$ to $a$ with $Y\subseteq V(P_a)\subseteq V(P)$ and $\col(P_a)\subseteq\col(P)$.
For $a=u,v$ use $v\to u,u\to v$, respectively, in $A$.
For $a\in V(P[v,x])\setminus\{v\}$ take $P_a=P[u,a]$.
If $e(P[u,v])>1$, then $\col(P[u,v])\subseteq C(\arc{vu})$, since otherwise replacing $P[u,v]$ by $u\to v$ reduces $e(P[u,v])$.
For $a\in V(P[u,v])\setminus\{u,v\}$, let $a'$ be its successor
on $P$ and $c$ the colour of $aa'$ on $P$.
Add $v\xrightarrow{c}u$ at the beginning of $P[u,a]$.

If $|L(P)|\ge5$, then $|S\setminus\col(P)|=s-e(P)+|L(P)|\ge n-|V(P)|$.
Choose $R\subseteq S\setminus\col(P)$ with $|R|=n-|V(P)|$.
For $U=V(P)$ and successively for each $i\in R$, take $\arc{ab}\in E(T_i)$ with $a\in U$ and $b\in V\setminus U$.
Extend $P_a$ by $a\xrightarrow{i}b$ to obtain $P_b$ and replace $U$ by $U\cup\{b\}$.
Thus $Y\subseteq V(P_b)$ and $\col(P_b)\subseteq\col(P)\cup R$ for every $b\in V$.
Write $\Gamma\setminus(\col(P)\cup R)=\{d\}$ and $X=\{a,b\}$ with $d\in C(\arc{ab})$.
Then $P_a$, extended by $a\xrightarrow{d}b$ if $b\notin V(P_a)$, satisfies~\eqref{eq:goal}.
Hence $L(P)=A$.
If $d\in B\cap C(\arc{uv})$, replacing $P[u,v]$ by $u\xrightarrow{d}v$ either decreases $e(P[u,v])$ or gives another minimizing path $P'$ with $d\in L(P')\setminus A$, contrary to the conclusion $L(P')=A$. Thus $B\subseteq C(\arc{vu})$.
\end{proof}

If $|A|=|F|=3$, Lemma~\ref{lem:singlehex} excludes $A=F$ and $A=G$.
Interchanging $y,w$ if necessary gives $|A\cap F|=2$.
If $|A|=4$ and $B\ne G$, then $A\cap F\ne\varnothing$ and $A\cap G\ne\varnothing$.
Claim~\ref{lem:bothstarts} gives $B\subseteq F$ or $B\subseteq G$.
For $|F|=3$ choose the labels with $B\subseteq G$.
For $|F|=4$ we have $B=G$ or $B\cap G=\varnothing$.
Thus $|A\cup F|=4$ or $|B|=|G|=2$ and $B\cap G=\varnothing$.

\emph{Case 1. $|A\cup F|=4$.}
Set $U=A\cup F$ and $D=B\cap G=J\setminus U$.
Every $(y,x)$-path $P$ uses at least three colours of $U$. Indeed, among any two unused colours of $U$, at least one lies in $A$ and at least one in $F$, since $|A|,|F|\ge3$. As $U=A\cup F$, we can choose distinct colours for $x\to z$ and $w\to y$, contrary to~\eqref{eq:extend}.
Likewise every $(w,z)$-path uses a colour of $D$, since the two colours of $D$ would otherwise suffice for $y\to w$ and $z\to x$.

Fix $f\in U$, set $L=U\setminus\{f\}$ and write $D=\{d,d'\}$ in either order.
By reversal assume $f\in A$.
Consider paths in $\TT_{S\cup L\cup\{d\}}$.
There is no $(w,x)$-path, since $d'\in G$ and $f\in A$ are unused.
For a $(y,z)$-path $P$, $d'\in B$ and~\eqref{eq:extend} force $F\subseteq L(P)$.
Since $F\subseteq U$ and $|F|\ge3$, we obtain $F=L$.
Thus every path $P$ from $y$ to $X$ in this collection satisfies $L\subseteq L(P)$.

Suppose a $(Y,X)$-path $P$ from $y$ uses $d$.
Then $|L(P)|=4$, so Lemma~\ref{lem:fourlimit}\partref{part:change} gives a path from $w$ to the last vertex of $P$ in the same collection.
That vertex must be $z$, implying $F=L$ and $f\in G$.
But $f\in G$ and $d'\in B$ exclude a $(w,z)$-path by~\eqref{eq:extend}.
Thus any $(Y,X)$-path using $d$ in this collection starts at $w$ and ends at $z$. If $f\notin F$, the unused colours $f\in G$ and $d'\in B$ would extend it at both ends. Hence $f\in A\cap F$.
In this event every $(Y,X)$-path in $\TT_{S\cup L}$ starts at $y$ and ends at $x$, since $f\in F$ excludes $F=L$.
For $f\in F\setminus A$, reversal interchanges $A,F$ and preserves $U,D$, so the same conclusion holds for paths using $d$.
Every $(Y,X)$-path $P$ avoiding $D$ has $|L(P)|\ge3$.
Indeed, if $f\in U\setminus L(P)$, the argument in $\TT$ or $\overleftarrow{\TT}$ gives $U\setminus\{f\}\subseteq L(P)$.

By Lemma~\ref{lem:fourlimit}\partref{part:four}, take a $(y,x)$-path $P$ with $|L(P)|\le4$.
If $L(P)=U$, take a $(Y,X)$-subpath and apply Lemma~\ref{obs:ends}\partref{p:drop} with $p=3$ if it still uses four exceptional colours.
Otherwise $L(P)\cap U=U\setminus\{f\}$ for some $f\in U$, say $f\in A$ by reversal.
Then $w\notin V(P)$, since otherwise $P$ or its extension by $x\xrightarrow{f}z$ gives~\eqref{eq:goal}.
Let $v$ be the first vertex of $X$ on $P$. Since $P$ omits $w$, the prefix $P[y,v]$ is a $(Y,X)$-path. It uses at most one colour of $D$. If it used one, it would have to start at $w$, a contradiction. Thus $L(P[y,v])=U\setminus\{f\}$.

In either case the minimum number of exceptional colours on a $(Y,X)$-path avoiding $D$ is three.
Fix such a minimum path with exceptional set $U\setminus\{f\}$. If a $(Y,X)$-path in $\TT_{S\cup (U\setminus\{f\})\cup\{d\}}$ uses $d\in D$, then $f\in A\cap F$. The original path starts at $y$ and ends at $x$ and the new one starts at $w$ and ends at $z$.
Moreover, $G=\Gamma^-(w)$ if $|G|=2$, by Lemma~\ref{prop:six}\partref{part:pairs}. Lemma~\ref{thm:order} with $Z=X$, $t=z$, $u=x$ and $D=B\cap G$ now gives $X=\{z\}$, a contradiction.

\emph{Case 2. $|B|=|G|=2$ and $B\cap G=\varnothing$.}
Set $H=A\cap F$, so $F=H\cup B$ and $A=H\cup G$.
Consider a path $P$ from $Y$ to $x$ with $|L(P)\cap G|\le1$.
\begin{enumerate}
\item\label{part:yfour} If $P$ starts at $y$, then $F\subseteq L(P)$ and $w\notin V(P)$, since $G\setminus L(P)\ne\varnothing$ and $G\subseteq A\setminus F$.
\item\label{part:wfour} If $P$ starts at $w$, then $|L(P)\cap G|=1$, $H\subseteq L(P)$ and $y,z\notin V(P)$ by~\eqref{eq:extend} with the starts interchanged.
Write $G\setminus L(P)=\{d\}$ and add $y\xrightarrow{d}w$ before $P$.
The resulting path $P'$ has $e(P'[y,w])=1$, so Claim~\ref{lem:bothstarts} gives $L(P')=A$.
Hence $L(P)\cap B=\varnothing$.
\end{enumerate}
In~\partref{part:yfour} we have $L(P)=F$.
Otherwise $P$ is a $(Y,\{x\})$-path with $|L(P)|=5$.
Lemma~\ref{obs:ends}\partref{p:drop} with $p=4$ gives a $(Y,\{x\})$-path $Q$ omitting one colour of $H$ and using at most one colour of $G$, contrary to $H\subseteq L(Q)$ in both~\partref{part:yfour} and~\partref{part:wfour}.

Apply Claim~\ref{lem:bothstarts} in $\overleftarrow{\TT}$ with starts $x,z$ and target $y$.
Its hypotheses hold since $|F|=4$, $F\cap A=H$ and $F\cap B=B$.
Since $G\subseteq A$, each colour of $G$ gives $z\to x$ in $\overleftarrow{\TT}$. The claim puts all colours of $G$ on the arc from the later start to the earlier one, so $x$ precedes $z$.
Reversing the path gives a $(y,x)$-path $P$ with $L(P)=F$.
Thus the minimum of $|L(P)|$ for $(Y,\{x\})$-paths avoiding $G$ is four.
By~\partref{part:wfour}, $|L(P)\cap G|=1$ forces $P$ to start at $w$ and $H\subseteq L(P)$, so $|L(P)|\ge3$.
Also $G=\Gamma^-(w)$ by Lemma~\ref{prop:six}\partref{part:pairs}.
Every $(y,x)$-path in $\TT_{S\cup F}$ omits $w$ by~\partref{part:yfour} and has exceptional set $F$. Hence it is a minimizing $(Y,\{x\})$-path. Since $G\subseteq A$, Lemma~\ref{thm:order} with $Z=\{t\}=\{x\}$, $u=z$ and $D=G$ excludes $z\to x$ as its last arc.

In $\overleftarrow{\TT}$ the roles of $B,G$ are interchanged and $B=\Gamma^+_{\TT}(z)=\Gamma^-_{\overleftarrow{\TT}}(z)$.
Apply the proof of this case to the reversed collection with $(y,w,x,z)$ replaced by $(x,z,y,w)$. The colour sets $(A,B,F,G)$ become $(F,G,A,B)$, so Lemma~\ref{thm:order} applies with starts $X$, targets $Y$, $t=y$, $u=w$ and $D=B$.
Reversing the resulting $(z,y)$-path gives a $(y,z)$-path $Q$ in $\TT$ with $|L(Q)\cap B|=1$.
By~\partref{part:wfour} in $\overleftarrow{\TT}$, $x,w\notin V(Q)$ and $L(Q)\cap G=\varnothing$.
As $x\notin V(Q)$ and $|B\setminus L(Q)|=1$, we can add $z\to x$ at the end of $Q$ in the remaining colour of $B$. Since $B\subseteq F=J\setminus G$ and $Q$ avoids $G$, this gives a $(y,x)$-path in $\TT_{S\cup F}$ ending with $z\to x$, a contradiction.
\end{proof}

\subsection{Three targets}

\begin{lemma}\label{lem:triples}
Let $|X|=3$ and $1\le|Y|\le3$.
Suppose $|\Gamma^+(x)|=2$ for every $x\in X$ and, if $|Y|\ge2$, $|\Gamma^-(y)|\ge2$ for every $y\in Y$.
Then some rainbow path satisfies~\eqref{eq:goal}.
\end{lemma}
\begin{proof}
We argue by induction on $|Y|$. Suppose there is no covering path.
For $x\in X$ write $A_x=\Gamma^+(x)$. A tournament has at most one vertex of indegree zero, so the three pairs $A_x$ partition $J$.

Fix $x\in X$ and write $X\setminus\{x\}=\{a,b\}$.
For $|Y|\le2$, Lemma~\ref{lem:singlehex} or~\ref{lem:pairhex} gives a covering path from $Y$ to $\{a,b\}$. Indeed, $A_a\subseteq J\cap C(\arc{ab})$ and $\Gamma^-(w)\subseteq J\cap C(\arc{yw})$ for distinct $y,w\in Y$. Both inclusions hold for either ordering and are equalities whenever the right side has size two.
For $|Y|=3$, the disjoint sets $\Gamma^-(y)$, $y\in Y$, partition $J$ into pairs. Apply induction in $\overleftarrow{\TT}$ with starts $\{a,b\}$ and targets $Y$, then reverse the path.

Choose a longest such path $P_x$, which is maximal under insertion. Let $Q$ be a longest rainbow path beginning with $P_x$ in its given colouring. Neither path contains $x$, since otherwise $P_x$ or the prefix of $Q$ ending at $x$ would cover $X\cup Y$.
By Lemma~\ref{lem:extend} with $A=V\setminus V(P_x)$, every unused colour $i$ gives $V\setminus V(Q)\allto V(Q)$ in $T_i$. Thus $T_i$ is not strong and $x$ sends arcs to $a,b$, so $i\in J\setminus(A_a\cup A_b)=A_x$.
Since $Q$ omits $x$, at least two colours are unused. They must be exactly the two colours of $A_x$. Hence
\begin{equation}\label{eq:omit}
 \col(Q)=\Gamma\setminus A_x,\qquad V(Q)=V\setminus\{x\}.
\end{equation}

\emph{Case 1. $|Y|=1$.}
Let $H$ be a rainbow path from $Y$ to $u\in X$.
For $v\in X\setminus\{u\}$, we must have $A_u\subseteq L(H)$ or $A_v\subseteq L(H)$.
Otherwise choose $i\in A_u\setminus L(H)$ and $j\in A_v\setminus L(H)$.
If $X\setminus V(H)=\{v,b'\}$, add $u\xrightarrow{i}v\xrightarrow{j}b'$ after $H$.
If $X\setminus V(H)=\{z\}$, add $u\xrightarrow{i}z$ after $H$.
In all cases we obtain~\eqref{eq:goal}.

Let $u\xrightarrow{c}v$ be the last exceptional arc of $Q$
and label $a,b$ so that $c\in A_b$.
For the first vertex $y$ of $Q$ set $P=Q[y,u]$ and $R=S\setminus\col(P)$.
By~\eqref{eq:omit}, $L(P)=A_a\cup(A_b\setminus\{c\})$.
Thus $|N_R^+[V(P)]|\ge|V(P)|+|R|=s+4=n-2$ by~\eqref{growth}.
For every $d\in A_x$ we have $N_{R\cup\{d\}}^+[V(P)]\cap\{x,b\}=\varnothing$.
Otherwise a subpath of $P$ starting at $y$, followed by an $(R\cup\{d\})$-rainbow path, after deleting closed subwalks, gives a path from $y$ to $x$ or $b$ omitting a colour of each of $A_x,A_b$.
Hence $N_R^+[V(P)]=V\setminus\{x,b\}$.
For $d\in A_x$ any $T_d$-arc from this set to $b$ would give $b\in N_{R\cup\{d\}}^+[V(P)]$.
Thus $b\allto V\setminus\{x,b\}$ in $T_d$ for all $d\in A_x$.

Hence $b$ is the unique vertex of indegree zero in $T_i[V\setminus\{x\}]$ for each $i\in A_x$, so $b$ depends only on $x$.
Define $f:X\to X$ by $f(x)=b$.
Suppose $f(b)=a$. Then $A_b\subseteq C(\arc{ax})$.
Since $a\in N_R^+[V(P)]$, a subpath of $P$ starting at $y$ and an $R$-rainbow path yield a $(y,a)$-path in $\TT_{S\cup L(P)}$ avoiding $x,b$.
Add $a\xrightarrow{c}x\xrightarrow{d}b$ at the end with $d\in A_x$, giving~\eqref{eq:goal}.
Thus $f(f(x))=x$ and $f(x)\ne x$ for every $x\in X$, impossible since $|X|=3$.

\emph{Case 2. $|Y|=2$.}
Label $Y=\{y,w\}$ so that $F=J\cap C(\arc{wy})$ and $G=J\cap C(\arc{yw})$ satisfy $|F|\ge|G|\ge2$.
Choose $x\in X$ with $|A_x\cap F|=|A_x\cap G|=1$ if possible.
Otherwise $F,G$ are unions of the sets $A_v$ for $v\in X$, so $|G|=2$ and $A_x=G$ for some $x\in X$.

Let $P$ be a $(Y,X)$-path from $u$ to $v$ with $L(P)\cap A_x=\varnothing$.
We first show that
\begin{equation}\label{eq:target}
 |L(P)|\le2\quad\Longrightarrow\quad v\in\{a,b\}\ \text{ and }\ L(P)=A_v .
\end{equation}
Suppose $|L(P)|\le2$.
If $v=a$ and $A_a\setminus L(P)\ne\varnothing$, add $a\to x\to b$ after $P$ using a colour of $A_a\setminus L(P)$ and one of $A_x$.
Interchange $a,b$ for $v=b$.
If $v=x$, choose $a$ with $A_a\setminus L(P)\ne\varnothing$ and add $x\to a\to b$ after $P$ in $A_x$ and $A_a\setminus L(P)$, respectively.
In each extension only one colour of $A_x$ is needed.
Write $Y\setminus\{u\}=\{u'\}$. If $|A_x\cap F|=|A_x\cap G|=1$, choose the colour in $A_x\cap C(\arc{u'u})$ for $u'\to u$ and the other colour of $A_x$ for the extension.
If $A_x=G$, the extension uses at most three of the four colours of $F$ and one of the two colours of $G$, so $u'\to u$ again has an unused colour.
This proves~\eqref{eq:target}.

If $|L(P)|=k>2$, list its exceptional colours as $d_1,\ldots,d_k$ in order.
By Lemma~\ref{obs:ends}\partref{p:drop} with $p=2$ and $i=2,1$, respectively, and~\eqref{eq:target}, both $\{d_1,d_2\}$ and $\{d_1,d_k\}$ belong to $\{A_a,A_b\}$.
This contradicts $d_2\ne d_k$ and $A_a\cap A_b=\varnothing$.

Let $a$ be the first vertex of $X$ on $P_x$ and $v$ the last vertex of $Y$ preceding $a$.
Set $P=P_x[v,a]$ and let $X\setminus\{x,a\}=\{b\}$.
By~\eqref{eq:omit}, $L(P)\cap A_x=\varnothing$, so~\eqref{eq:target} gives $L(P)=A_a$ and no $(Y,X)$-path uses a proper subset of $A_a$ as its exceptional colour set.
For $d\in A_b$, no $(Y,X)$-path in $\TT_{S\cup A_a\cup\{d\}}$ uses $d$, since its exceptional colour set would be neither $A_a$ nor $A_b$.
Lemma~\ref{lem:span} with $Z=X$ and $p=2$ gives $S\subseteq\col(P)$.
By~\eqref{eq:omit}, $\col(P_x[a,b])\subseteq A_b$, impossible since $d^-_{T_i}(b)=0$ for every $i\in A_b$.

\emph{Case 3. $|Y|=3$.}
We claim that for every $(Y,X)$-path $P$ ending at $x\in X$,
\begin{equation}\label{eq:sole}
 |L(P)|\le1\quad\Longrightarrow\quad L(P)\cap A_x\ne\varnothing.
\end{equation}
Otherwise $L(P)\cap(A_x\cup A_a)=\varnothing$ for some $a\in X\setminus\{x\}$.
Let $\{b\}=X\setminus\{x,a\}$.
Let $y$ be the first vertex of $P$ and choose $d\in\Gamma^-(y)\setminus L(P)$.
Since the sets $\Gamma^-(y)$ for $y\in Y$ partition $J$ and $|L(P)|\le1$, some $w\in Y\setminus\{y\}$ satisfies $\Gamma^-(w)\cap L(P)=\varnothing$.
Let $v\in X$ be the unique vertex with $d\in A_v$.
As $d\notin\Gamma^-(w)$ and $|A_v|=|\Gamma^-(w)|=2$, choose $f\in\Gamma^-(w)\setminus A_v$.
Write $Y\setminus\{y,w\}=\{u\}$ and add $u\xrightarrow{f}w\xrightarrow{d}y$ before $P$.
Since $d,f$ lie in distinct sets among $\{A_v:v\in X\}$, choose $i\in A_x\setminus\{d,f\}$ and $j\in A_a\setminus\{d,f\}$.
Adding $x\xrightarrow{i}a\xrightarrow{j}b$ at the end gives~\eqref{eq:goal}.

In particular, there is no $S$-rainbow path from $Y$ to $X$.
For $R\subseteq S$ let $U_R=N_R^+[Y]$.
Since $|Y|+|X|+s=n$, Lemma~\ref{lem:growth} gives
\begin{equation}\label{eq:chain}
 |U_R|=3+|R|,\qquad V\setminus U_R=N_{S\setminus R}^-[X].
\end{equation}
The sets $U_R$ are linearly ordered by inclusion.
Otherwise take $u\in U_R\setminus U_{R'}$ and $v\in U_{R'}\setminus U_R$.
By~\eqref{eq:chain}, $v$ reaches $X$ in $\TT_{S\setminus R}$ and $u$ reaches $X$ in $\TT_{S\setminus R'}$.
Choose $x,x'$ as the first vertices of $X$ on the respective paths.
Choose $d\in J\setminus(A_x\cup A_{x'})$, possible since the two pairs cover at most four colours.
If $u\xrightarrow{d}v$, join an $R$-rainbow path from $Y$ to $u$ to the chosen path from $v$ to $x$ by this arc.
By~\eqref{eq:chain} the first part lies in $U_R$ and the second outside it.
Starting at the last vertex of $Y$ gives a $(Y,X)$-path $P$ to $x$ with $L(P)=\{d\}$, contrary to~\eqref{eq:sole}.
If $d\in C(\arc{vu})$, interchange $(R,u,x)$ and $(R',v,x')$.

Sets $U_R$ with equal $|R|$ now coincide by~\eqref{eq:chain}.
Thus $U_R=Y\cup\{v_1,\ldots,v_{|R|}\}$ for a fixed order $v_1,\ldots,v_s$ of $V\setminus(X\cup Y)$.
Let $V_0=Y$, $V_i=\{v_i\}$ for $i\in[s]$ and $V_{s+1}=X$.
For $c\in S$ and $0\le i<s$, take $R\subseteq S\setminus\{c\}$ with $|R|=i$.
Every arc of $T_c$ from $U_R$ to $V\setminus U_R$ has its head in $U_{R\cup\{c\}}\setminus U_R=\{v_{i+1}\}$.
A jump from $V_i$ to $V_j$ with $j\ge i+2$ would violate
this conclusion, since $i\le s-1$. Thus $T_c$ has no jump.
Since $T_c$ is strong, it has an arc from
$\bigcup_{j=0}^{i}V_j$ to $\bigcup_{j=i+1}^{s+1}V_j$
for every $0\le i\le s$, so $T_c$ has an arc from $V_i$ to $V_{i+1}$ for every $0\le i\le s$.

If $\arc{ux}\in E(T_d)$ with $d\in J$, $u\notin X$ and $x\in X$, then $u\in U_S=V\setminus X$.
An $S$-rainbow path from $Y$ to $u$, starting at its last vertex of $Y$, followed by $u\xrightarrow{d}x$ forces $d\in A_x$ by~\eqref{eq:sole}, contradicting $d\in C(\arc{ux})$.
Fix $c\in S$ and $x^*\in X$ with $\arc{v_sx^*}\in E(T_c)$.
Consider $\arc{uv_j}\in E(T_d)$ with $d\in J$, $u\in V_i$ and $0\le i<j\le s$.
Use $u\xrightarrow{d}v_j$ and $v_s\xrightarrow{c}x^*$.
The $i+s-j\le s-1$ steps from $Y$ to $u$ and from $v_j$ to $v_s$ along consecutive levels can use distinct colours of $S\setminus\{c\}$.
This gives a $(Y,X)$-path to $x^*$ with sole exceptional colour $d$, so $d\in A_{x^*}$ by~\eqref{eq:sole}.
But $L(P_{x^*})\cap A_{x^*}=\varnothing$ by~\eqref{eq:omit}.
Thus $P_{x^*}$ must cross all $s+1$ positions using only
the $s$ colours of $S$. Each arc coloured in $S$ crosses at most
one position, a contradiction.
\end{proof}

\Needspace{6\baselineskip}

\begin{proof}[Proof of Theorem~\ref{main}\partref{part:positive}]
Necessity follows by taking directed subpaths of a transversal Hamilton cycle.
For sufficiency, suppose no such cycle exists. Lemma~\ref{prop:six} gives sets $Y,X$ for which there is no covering path, with $1\le|Y|\le|X|$ and $|X|\in\{2,3\}$.
If $|X|=2$, the colour bounds in~\partref{part:pairs} give a covering path by Lemma~\ref{lem:singlehex} when $|Y|=1$ and Lemma~\ref{lem:pairhex} when $|Y|=2$.
If $|X|=3$, the bounds in~\partref{part:triples} give a covering path by Lemma~\ref{lem:triples}. Both cases contradict the choice of $Y,X$.
\end{proof}

\section{Proof of Theorem~\ref{main}\partref{part:negative}}\label{sec:construction}
We first extend a collection on $U$ so that every transversal Hamilton cycle of the extension induces a rainbow Hamilton path on $U$ starting at $r$. The orientations on $\{r,q_1,\ldots,q_s\}$ follow~\cite[Proposition~1.5]{CKLS}.

\begin{lemma}\label{lem:lift}
Let $\TT=(T_c:c\in K)$ be a collection of $m\ge2$ tournaments on an $m$-set $U$ with $|K|=m$.
Suppose that for every $u\in U$ there is a rainbow path from $r\in U$ to $u$.
For integers $0\le h\le s$, $s\ge1$, there is a strongly rainbow-connected collection $\TT'$ of $m+s$ tournaments on $m+s$ vertices with $\TT'_K[U]=\TT$ and exactly $h$ strong tournaments.
Every transversal Hamilton cycle of $\TT'$ induces on $U$ a $K$-rainbow Hamilton path from $r$.
\end{lemma}
\begin{proof}
Take $W=\{q_1,\ldots,q_s\}$ and $L$ with $W\cap U=L\cap K=\varnothing$ and $|W|=|L|=s$.
Define $\TT'=(T'_c:c\in K\cup L)$ on $U\cup W$.
Let $q_0=r$ and choose $L^+\subseteq L$ with $|L^+|=h$.
For $c\in K$ let $T'_c[U]=T_c$.
For $c\in L$ take any tournament $T'_c[U\setminus\{r\}]$.
The table specifies $C_{\TT'}(e)$ on the remaining pairs, with $C_{\TT'}(\arc{vu})=(K\cup L)\setminus C_{\TT'}(\arc{uv})$.
\[
\begin{array}{c|c|l}
 e & C_{\TT'}(e) & \text{Range}\\\hline
 \arc{ru} & C_{\TT}(\arc{ru})\cup L^+ & u\in U\setminus\{r\}\\
 \arc{q_iq_{i-1}} & L & 1\le i\le s\\
\arc{q_iq_j} & K\cup L & 0\le i<j\le s,\ j-i\ge2\\
 \arc{uq_j} & K\cup L & u\in U\setminus\{r\},\ j\in[s]
\end{array}
\]

For $0\le j<i\le s$, colour $q_iq_{i-1}\cdots q_j$ with distinct colours of $L$. In the reverse direction $q_j\to q_i$ admits every colour of $K$. Moreover, $U\allto W$ in each $T'_c$ with $c\in K$.

It remains to reach an arbitrary $v\in U$. Fix a $K$-rainbow path $P$ from $r$ to $v$, possibly the trivial path.
From $q_i$ follow $q_i\cdots q_1r$ in distinct colours of $L$ and then $P$. From $u\in V(P)$ take $P[u,v]$.
For $u\in U\setminus V(P)$, add $u\xrightarrow{c}q_1\xrightarrow{d}r$ at the beginning of $P$, where $c\in K\setminus\col(P)$ and $d\in L$. Such a colour $c$ exists since $e(P)<m=|K|$.

For $c\in K$, $d^+_{T'_c}(q_s)=0$.
For $c\in L\setminus L^+$, $U\setminus\{r\}\allto\{r,q_1,\ldots,q_s\}$ in $T'_c$.
For $c\in L^+$, $r\allto U\setminus\{r\}\allto\{q_1,\ldots,q_s\}$ and $q_s\to\cdots\to q_1\to r$ in $T'_c$.
Thus $\{c:T'_c\text{ is strong}\}=L^+$.

For $i\in[s]$ let $W_i=\{q_i,\ldots,q_s\}$.
By the table, $\arc{q_iq_{i-1}}$ is the unique arc of $\TT'$ from $W_i$ to $(U\cup W)\setminus W_i$.
Every transversal Hamilton cycle therefore uses the entire path $q_s\cdots q_1r$, exhausting $L$.
The remaining vertices of $U$ follow $r$ in a $K$-rainbow Hamilton path on $U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\partref{part:negative}]
Let $U_0=\{r\}$ and $U_i=\{u_i,v_i\}$ for $i\in[3]$, all disjoint.
Define $\TT=(T_c:c\in\Gamma)$ on $V=\bigcup_{i=0}^3U_i$, where $\Gamma=A\mathbin{\dot\cup}B\mathbin{\dot\cup}D$ with $A=\{a_1,a_2,a_3\}$, $B=\{b_1,b_2\}$ and $D=\{d_1,d_2\}$.
Use the orientation of the three pairs in Le~\cite[Section~2, Lemma~1(c)]{Le}, namely $C(\arc{u_iv_i})=B$ for every $i\in[3]$.
For $0\le i<j\le3$, $u\in U_i$ and $v\in U_j$, set $C(\arc{uv})=\{c\}$ if $u\xrightarrow{c}v$ occurs below, and $C(\arc{uv})=\varnothing$ otherwise.
For each specified pair take $C(\arc{vu})=\Gamma\setminus C(\arc{uv})$.
\[
 r\xrightarrow{a_1}u_1\xrightarrow{b_1}v_1\xrightarrow{a_2}u_2\xrightarrow{b_2}v_2\xrightarrow{a_3}u_3,\qquad
 r\xrightarrow{a_3}v_1\xrightarrow{d_1}u_1\xrightarrow{a_1}v_2\xrightarrow{d_2}u_2\xrightarrow{a_2}v_3.
\]
For $i\in[3]$ set $K_i=\bigcup_{u\in U_{i-1},\,v\in U_i} C(\arc{uv})$.
Then $(K_1,K_2,K_3)=(\{a_1,a_3\},\{a_1,a_2\},\{a_2,a_3\})$.
Since $K_1\cap K_2\cap K_3=\varnothing$, for each $c\in\Gamma$ there is an $i$ with $c\notin K_i$. No forward arc skips a level, so $\bigcup_{j=i}^3U_j\allto\bigcup_{j=0}^{i-1}U_j$ in $T_c$. Thus none of the seven tournaments is strong.

To see that the collection is strongly rainbow-connected, fix distinct $p,q\in V$. Choose a prefix $P$ of one of the two displayed paths ending at $q$, taking $P=r$ if $q=r$. If $p\in V(P)$, use $P[p,q]$. Otherwise $p\ne r$ and $|C(\arc{pr})|\ge6>e(P)$, so we may add $p\to r$ at the beginning of $P$ in an unused colour.

Suppose $H$ is a rainbow Hamilton path starting at $r$.
Every forward arc is from $U_{i-1}$ to $U_i$ for some $i\in[3]$,
with a colour in $K_i\subseteq A$. To reach $U_3$ from $r$, the path $H$ needs three forward arcs. A backward arc before the first visit to $U_3$ would force a fourth, impossible since $|A|=3$.
The only choices of distinct colours from $K_1,K_2,K_3$ in order are $(a_1,a_2,a_3)$ and $(a_3,a_1,a_2)$.
In each case the first and last vertices of $H$ in each of $U_1,U_2$ are distinct. It therefore visits both pairs in full before reaching $U_3$, so only the second vertex of $U_3$ remains to be visited. Hence
\[
H=ru_1v_1u_2v_2u_3v_3
\quad\text{or}\quad
H=rv_1u_1v_2u_2v_3u_3.
\]
All colours of $A$ have been used. The three arcs within the pairs now require three distinct colours of $B$ in the first case and of $D$ in the second. Both are impossible since $|B|=|D|=2$.

Deleting the arc entering $r$ from a transversal Hamilton cycle would give such a path.
This proves the case $n=7$.
For $n>7$, apply Lemma~\ref{lem:lift} with $m=7$ and $s=n-7$.
\end{proof}

\section*{Declaration of AI use}

GPT-6.3 Astra was used to assist in the development and refinement
of the proofs, as well as in the preparation of the manuscript.
The author independently verified the proofs and takes full
responsibility for the content and correctness of the paper.

\end{document}